\pdfoutput=1
\providecommand{\venue}{arxiv}
\def\venueprb{prb}
\newif\ifprb
\ifx\venue\venueprb\prbtrue\fi
\ifprb
\documentclass[aps,prb,reprint,superscriptaddress,floatfix,longbibliography]{revtex4-2}
\else
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\ifprb
\makeatletter
\def\v@arraymacros{\@array\@tabular\@tabarray\array\endarray\endtabular\@mkpream\@classx\insert@column
  \@arraycr\@xarraycr\@xargarraycr\@yargarraycr\@arrayacol\@tabacol}
\def\v@save#1{\expandafter\let\csname v@saved@\string#1\endcsname#1}
\def\v@restore#1{\expandafter\let\expandafter#1\csname v@saved@\string#1\endcsname}
\expandafter\@tfor\expandafter\v@m\expandafter:\expandafter=\v@arraymacros\do{\expandafter\v@save\v@m}
\AtBeginDocument{%
  \expandafter\@tfor\expandafter\v@m\expandafter:\expandafter=\v@arraymacros\do{\expandafter\v@restore\v@m}%
  \expandafter\let\csname endtabular*\endcsname\endtabular
  \prepdef\endtabular{\endtabular@hook}\prepdef\endarray{\endarray@hook}\prepdef\@tabular{\tabular@hook}}
\makeatother
\fi
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Green's-function windings are not phase invariants in interacting fermion chains},pdfauthor={Yan Ru Pei},pdfkeywords={Green's-function zeros, interacting topological invariants, BDI class, Fidkowski-Kitaev, finite-depth local unitaries, symmetric mass generation}}

\ifprb
\newtheoremstyle{aps}{\topsep}{\topsep}{\normalfont}{\parindent}{\itshape}{.}{ }{}
\theoremstyle{aps}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{conjecture}{Conjecture}
\newtheorem{definition}{Definition}
\newtheorem{remark}{Remark}

\else
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\fi
\ifprb
\newenvironment{widetable}{\begin{table*}}{\end{table*}}
\newenvironment{widefigure}{\begin{figure*}}{\end{figure*}}
\newenvironment{widedisplay}{\begin{widetext}}{\end{widetext}}
\newcommand{\tabnote}[2]{\par\noindent$^{#1}$#2}
\newcommand{\captionnotes}[1]{}
\newcommand{\tablenotes}[1]{\par\smallskip{\footnotesize\raggedright#1\par}}
\newcommand{\sumcolA}{4.4cm}
\newcommand{\sumcolB}{2.9cm}
\newcommand{\vsep}{\\}
\newcommand{\vamp}{&}
\newcommand{\vnl}{\\&}
\newcommand{\vnlq}{\\&\quad}
\newcommand{\varx}{}
\newcommand{\varq}{&\quad}
\newcommand{\vann}{\nonumber\\&\qquad}
\newcommand{\vlines}[1]{\begin{gathered}#1\end{gathered}}
\newcommand{\valigned}[1]{\begin{aligned}#1\end{aligned}}
\newcommand{\bibtitle}[1]{#1}
\newcommand{\pubids}[2]{}
\newcommand{\bibeprint}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\else
\newenvironment{widetable}{\begin{table}}{\end{table}}
\newenvironment{widefigure}{\begin{figure}}{\end{figure}}
\newenvironment{widedisplay}{}{\ignorespacesafterend}
\newcommand{\tabnote}[2]{$^{#1}$#2}
\newcommand{\captionnotes}[1]{ #1}
\newcommand{\tablenotes}[1]{\ignorespaces}
\newcommand{\sumcolA}{3.1cm}
\newcommand{\sumcolB}{1.9cm}
\newcommand{\vsep}{\qquad}
\newcommand{\vamp}{}
\newcommand{\vnl}{}
\newcommand{\vnlq}{}
\newcommand{\varx}{&}
\newcommand{\varq}{&}
\newcommand{\vann}{&&}
\newcommand{\vlines}[1]{#1}
\newcommand{\valigned}[1]{#1}
\newcommand{\bibtitle}[1]{\emph{#1}}
\newcommand{\pubids}[2]{, \href{https://doi.org/#1}{doi:#1}, \href{https://arxiv.org/abs/#2}{arXiv:#2}}
\newcommand{\bibeprint}[2]{\href{https://arxiv.org/abs/#1}{arXiv:#1} (#2)}
\newenvironment{acknowledgments}{\section*{Acknowledgments}}{}
\fi
\newcommand{\Z}{\mathbb Z}

\newcommand{\C}{\mathbb C}

\newcommand{\1}{\mathbf 1}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\newcommand{\Wn}{W}
\newcommand{\Nn}{N_1}
\newcommand{\T}{\mathcal T}
\newcommand{\Sig}{\hat\Sigma}
\newcommand{\smin}{\sigma_{\min}}

\newcommand{\setfrontmatter}{%
\title{Green's-function windings are not phase invariants in interacting fermion chains}
\ifprb
\author{Yan Ru Pei}
\email[Contact author: ]{yanrpei@gmail.com}
\affiliation{Independent researcher, USA}
\else
\author{Yan Ru Pei\\[0.3em]\small Independent researcher, USA\\[0.1em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\fi
\date{Website revision, December 16, 2026}}
\ifprb\else\setfrontmatter\fi

\begin{document}
\ifprb\setfrontmatter\else\maketitle\fi

\begin{abstract}
Windings of the zero-frequency single-particle Green's function are widely used to diagnose interacting
topological phases of one-dimensional fermion chains. Such windings are known to change through Green's-function
zeros, or under a change of the Hamiltonian, without a phase transition. We show that the winding of the
elementary fermion field is not constant on a gapped symmetric phase even modulo the interacting classification,
and even when both states compared have zero-free Green's functions. An exact identity moves a dressing circuit
from the field onto the state and the Hamiltonian. A finite-depth local circuit built from gates
$e^{i\theta K}$ with Hermitian, parity-even generators $K$ that are even under unitary protecting symmetries
and odd under antiunitary ones then gives a path within the same phase at constant many-body spectrum.
With such dressings the winding changes by one
in the trivial phase of a Majorana chain of class BDI, takes every value modulo eight in the trivial phase of the
Fidkowski--Kitaev eight-chain model, and goes from minus one to minus two inside the Kitaev phase, so that even its
parity, the Green's-function form of the class-D index, is not a phase label. In the phase of the fully dimerized
spinful Peierls--Hubbard chain of Manmana and co-workers it changes by two, also with bond inversion kept. The
winding is invariant along zero-free gapped paths. In our examples the change occurs at a Green's-function zero
along a constant-spectrum path. We give sufficient conditions for invariance, including suitable Gaussian and
finite-component dressings, and for invariance modulo eight for a class of Clifford monomial dressings of
stabilizer states. A computed winding therefore cannot by itself certify an interacting phase.
\end{abstract}
\ifprb\maketitle\fi

\section{Introduction}\label{sec:intro}

Green's-function invariants are attractive diagnostics of interacting topological phases because they are
computable from single-particle data that numerical methods already produce. In one dimension the relevant object
is the winding of the zero-frequency Green's function $G(0,k)$ of the elementary fermion field, equivalently of the
topological Hamiltonian $-G^{-1}(0,k)$ \cite{WangQiZhang2010,WangZhang2012,WangYan2013}. Such windings have been
computed with the density-matrix renormalization group for interacting dimerized chains \cite{Manmana2012}, with
quantum Monte Carlo for interacting topological insulators \cite{HePartI}, and at a topological Mott transition in
one dimension \cite{Yoshida2014}, where they serve to characterize the interacting phase.

The question of whether such a winding labels the phase was raised by Gurarie \cite{Gurarie2011}, who showed that
zeros of the Green's function, as well as poles, can change the invariant without zero-energy excitations. Turning
to the one-dimensional chains of class BDI, he wrote that ``it is not currently clear why the topological
invariant considered there had to change by 4 (by 8 if one works with Majorana chains instead of Dirac chains
considered here) and not by 1 as would have been natural here'' (Ref.~\cite{Gurarie2011}, Sec.~VI and App.~C).
Manmana, Essin, Noack and Gurarie \cite{Manmana2012} note in their introduction that these invariants ``do not
necessarily correspond in a simple way to phases of matter''. Restricting to charge-conserving chains, for which,
following Refs.~\cite{FidkowskiKitaev2010,FidkowskiKitaev2011,TurnerPollmannBerg2011}, they take the interacting
classification to have four phases labelled by the invariant modulo four, they conclude that their computations of the winding $\Nn$
``provide unambiguous determination of the topological phase for each model we consider'' (their Sec.~I).
For the Fidkowski--Kitaev model \cite{FidkowskiKitaev2010,FidkowskiKitaev2011}, which they write as two
Peierls--Hubbard chains coupled by a Heisenberg interaction, Manmana \emph{et al.}\ found that the invariant ``is
either 0 or 4, even though it has only one phase'' (their Sec.~V); in its eight-chain Majorana form, You, Wang, Oon
and Xu \cite{You2014} found windings $0$ and $8$ in the trivial phase at first order in the hopping, separated by a line
of zeros; there the SO(7) flavour symmetry of the interaction makes the Green's function diagonal and
flavour-independent, so the winding can only change in steps of eight. Zhao, Mai, Bradlyn and Phillips \cite{Zhao2023} showed that the
Green's-function expression for the Hall conductance changes when the chemical potential traverses a band of zeros, a process that does not change the
many-body ground state, and Setty \emph{et al.}~\cite{Setty2024} showed the same for the winding $N_3$ in the
Hatsugai--Kohmoto model, whose interaction is local in momentum and non-local in real space. In the converse
direction, Pangburn and Gingras \cite{PangburnGingras2026} showed, in coupled spinful SSH--Hubbard chains, that an
inter-chain spin--spin interaction can trivialize the many-body ground state while the Green's-function invariant
stays fixed; see also He \emph{et al.}~\cite{He2016}.

These results leave open whether the winding of the elementary field, reduced modulo the interacting classification
($\Z_8$ in class BDI, $\Z_4$ in Manmana's setting), is constant on a gapped symmetric phase of a local
one-dimensional chain, when the comparison is made between states without Green's-function zeros. The theorems
behind the topological Hamiltonian do not settle this: they show that the winding cannot change along a gapped path
on which $G(0,k)$ stays free of zeros \cite{Gurarie2011,WangZhang2012}, and they say nothing about two zero-free
states joined only by paths that cross zeros. Here two states are in the same phase if they are joined by a
symmetric gapped path, or by a finite-depth local unitary of symmetric gates
\cite{ChenGuWen2010,ChenGuWen2011,FidkowskiKitaev2011}; we take the gates to be $e^{i\theta K}$ with symmetric
generators $K$, so that scaling the angles gives an explicit symmetric path along which the many-body spectrum is
constant. We do not stack ancillas: each witness is
joined to its reference by such a path in the same Hilbert space, so it also lies in the reference's phase under
the coarser equivalence that allows stacking.

In this paper we show that it is not. Each of our witnesses is a symmetric, finite-depth local unitary $U$ applied
to a zero-free reference state; both the reference and the dressed elementary Green's function are zero-free, and
the winding differs by an amount that is not a multiple of eight (BDI) or four (Manmana's setting). A continuous
gapped path between these endpoints with a fixed cell convention and a well-defined winding wherever $G(0,k)$
is invertible must cross a zero. Along our gate paths this happens at constant spectrum.
Concretely:
\begin{itemize}
  \item in a Majorana chain of class BDI, a depth-two dressing of the trivial state changes the winding from $0$ to
  $+1$ (Theorem~\ref{thm:bdi}\,(a));
  \item in the trivial phase of the Fidkowski--Kitaev eight-chain model, a single layer of commuting gates realizes
  every residue modulo eight (Theorem~\ref{thm:bdi}\,(b));
  \item inside the Kitaev phase, a two-layer dressing changes the winding from $-1$ to $-2$
  (Theorem~\ref{thm:bdi}\,(c));
  \item in the phase of the fully dimerized spinful Peierls--Hubbard chain of Manmana \emph{et al.}, dressings
  change $\Nn$ from $0$ to $2$ (to $\pm2$ in the second witness) with no zero-energy edge states, with bond
  inversion broken in one witness and kept in the other (Theorem~\ref{thm:manmana}).
\end{itemize}
Witnesses (a) and (c) change the winding by an odd amount, so even its parity is not a phase label. With time
reversal the parity is the sign $\operatorname{sgn}[\det D(0)\det D(\pi)]$, the Green's-function form of the
class-D $\Z_2$ index \cite{Kitaev2001}, while the many-body class-D index of the state cannot change
(Corollary~\ref{cor:classD}).

The decisive step is elementary: the Green's function of the dressed field in one state equals the Green's function
of the elementary field in the dressed state, with the Hamiltonian conjugated accordingly (Lemma~\ref{lem:transfer}).
A dressing that changes the field is therefore a motion of the state inside its phase. The witnesses thus show that
the elementary-field winding varies between states of one phase; equivalently, it is a field-dependent winding, a
function of the Hamiltonian and the field $(H,F)$, not of the phase. We then prove sufficient conditions for
invariance
(Proposition~\ref{prop:P012} and Theorem~\ref{thm:clifford}): the winding is preserved by symmetric Gaussian
dressings, by finite-component dressings of cluster product states (exactly, or modulo eight between two such
dressings), and modulo eight by Clifford monomial dressings of stabilizer states. These conditions are sufficient,
not necessary. Table~\ref{tab:summary} summarizes the results and Fig.~\ref{fig:schematic} shows the mechanism on
the Kitaev chain.

For numerical practice the consequence is direct. A winding computed from the elementary-field Green's function,
however accurately, is a field-dependent winding: two states of one phase can give different values, and no
reduction modulo the interacting classification removes the difference, even when both Green's functions are
zero-free. What survives is the set of sufficient conditions above. The winding is unchanged by symmetric Gaussian
finite-depth dressings of any state; it is fixed, exactly or modulo eight, along dressings of a cluster product
state that keep gates and clusters in finite components; and for zero-free Clifford monomial dressings of a
stabilizer state it equals the Fidkowski--Kitaev $\Z_8$ index of the state modulo eight. Outside these conditions
a phase label has to come from the state itself, for example from that $\Z_8$ index \cite{FidkowskiKitaev2011},
which can be read off from the entanglement spectrum of a matrix-product state \cite{TurnerPollmannBerg2011} or
from a partial time-reversal transformation \cite{Shapourian2017}. A related remark concerns symmetric mass
generation. Golterman and Shamir conjecture that propagator zeros in a symmetric-mass-generation phase can be
avoided by an interpolating set that contains composite as well as elementary fields \cite{GoltermanShamir2025}. In
the Majorana chains studied here, every Hamiltonian with a product ground state admits a zero-free set of composite
fields, whichever phase it is in (Proposition~\ref{prop:zerofree}), so the existence of such a set does not by
itself distinguish phases.

Section~\ref{sec:setting} fixes the fields, the winding with its orientation, the notion of phase, and the
background on the interacting indices that the results are compared with.
Section~\ref{sec:main} states the results, each followed by its implications and a proof idea.
Section~\ref{sec:mechanism} works through the mechanism on the Kitaev chain. Section~\ref{sec:discussion}
discusses prior work, what the results imply for numerics, and what they leave open. Appendix~\ref{app:transfer}
proves the transfer identity, Appendices~\ref{app:bdi} and~\ref{app:manmana} give the constructions and their exact
verification, Appendix~\ref{app:invariance} proves the invariance conditions, and Appendix~\ref{app:zerofree}
proves the product-state statement.

\begin{widetable}[t]
\centering
\newcommand{\summarytabnotes}{\tabnote{a}{One layer of commuting
gates that overlap; as layers of disjoint gates its depth is at most four.} \tabnote{b}{Between the dressings with offsets
$0$ and $s$; the undressed reference has $G_c\equiv0$.} \tabnote{c}{Intra-dimer arrangement, $\Nn=0$ (Fig.~1 of
Ref.~\cite{Manmana2012}).} \tabnote{d}{In the cluster-adapted cell assignment; zero-freeness holds in every assignment.}}
\caption{Summary of results. The first three rows are Majorana chains of class BDI. Upper block: witnesses that the elementary-field winding is not a phase invariant;
each dressing is symmetric, finite-depth and translation-covariant, each gate path keeps the many-body spectrum
constant, and both the reference and the dressed elementary Green's functions are zero-free. Middle block:
sufficient conditions for invariance, under the hypotheses of the cited statements. Lower block: zero-free
composite field sets. ``Exact'' means a closed form or exact rational arithmetic. In the row marked ``margin''
the coefficients, which lie in $\mathbb Q(\sqrt3)$, were identified from double-precision values, and the winding
follows from a Rouch\'e margin that exceeds the numerical error by many orders of magnitude
(Appendix~\ref{app:manmana}). The spinful symmetries are those of Table~\ref{tab:symm}.\captionnotes{\summarytabnotes}}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l l >{\raggedright\arraybackslash}p{\sumcolA} >{\raggedright\arraybackslash}p{\sumcolB} l l l@{}}
\toprule
Setting & Phase & Symmetries kept & Depth / period & $\Wn$ or $\Nn$ & Evidence & Statement \\
\midrule
Majorana chain & trivial & $\T$, parity, transl.\ 3 sites & 2 / 3 sites & $0\to+1$ & exact & Thm.~\ref{thm:bdi}(a)\\
FK 8 chains & trivial & $\T$, parity, transl.\ 1 cell & 1 commuting layer$^a$ / 1 cell & $0\to\sum_\alpha s_\alpha$\,$^b$ & closed form & Thm.~\ref{thm:bdi}(b)\\
Kitaev chain & Kitaev & $\T$, parity, transl.\ 4 sites & 2 / 4 sites & $-1\to-2$ & closed form & Thm.~\ref{thm:bdi}(c)\\
Peierls--Hubbard & dimer$^c$ & all of Table~\ref{tab:symm} except inversion & 2 / 1 cell & $0\to2$ & margin & Thm.~\ref{thm:manmana}(a)\\
Peierls--Hubbard & dimer$^c$ & all of Table~\ref{tab:symm}; inversion in the variant only & 1 / 1 cell & $0\to\pm2$ & exact & Thm.~\ref{thm:manmana}(b)\\
\midrule
Gaussian & any & $\T$ & finite depth & preserved & proof & Prop.~\ref{prop:P012}(P0)\\
Cluster products & any & $\T$ & finite comp. & exact; mod 8 & proof & Prop.~\ref{prop:P012}\\
Clifford monomials & stabilizer & $\T$ & $\theta\in\frac\pi4\Z$ & mod 8 & proof & Thm.~\ref{thm:clifford}\\
\midrule
Composite fields & product & $\T$ & --- & $\Wn(F)=0$\,$^d$ & proof & Prop.~\ref{prop:zerofree}\\
\bottomrule
\end{tabular}
\tablenotes{\summarytabnotes}
\end{widetable}

\begin{widefigure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1.pdf}
\caption{Same phase, different winding. (a)~The Kitaev sweet spot $\psi$, the ground state of $H=\sum_x i\,c'_xc_{x+1}$,
dressed by the two-layer relay $U$ of Theorem~\ref{thm:bdi}(c) along a two-leg path: $\theta_1$ from $0$ to
$\pi/3$ at $\theta_2=0$, then $\theta_2$ from $0$ to $\pi/8$ at $\theta_1=\pi/3$. By Lemma~\ref{lem:transfer}, the
Green's function of the dressed field $U^\dagger cU$ in $\psi$ equals that of the elementary field $c$ in the
dressed state $U\psi$. Every gate is symmetric, and $UHU^\dagger$ is unitarily equivalent to $H$, so along the
path the Hamiltonian stays symmetric and keeps the spectrum of $H$ (levels drawn schematically), with the unique
gapped ground state $U\psi$. The winding $\Wn(c)$ of the elementary field is $-1$ on the first leg, except at
$\theta_1=\pi/4$, where $D(k)=0$ for every $k$; on the second leg it changes from $-1$ to $-2$ at
$\theta_2=\pi/12$ (star), where $\det D(k)$ vanishes at $k=0$; here and in (b), $k$ is the momentum of the
four-site supercell, written $K$ in Sec.~\ref{sec:mechanism}. (b)~$\Wn(c)$ and the zero indicators $\min_k|\det D(k)|$ (solid, left axis) and
$\min_k\smin(D(k))$ (dashed, right axis) against $\theta_2$ at $\theta_1=\pi/3$, from the closed form
$\det D(k)=-\tilde c^{\,3}e^{-ik}(\tilde c+\tilde s e^{-ik})$, $\tilde c=-\tfrac12\cos2\theta_1\cos2\theta_2$,
$\tilde s=-\tfrac12\sin2\theta_1\sin2\theta_2$, which gives $\Wn=-2$ for $|\tan2\theta_1\tan2\theta_2|>1$ and
$\Wn=-1$ otherwise. On this range the Green's function has zeros only at $|\tan2\theta_1\tan2\theta_2|=1$ ($\theta_2=\pi/12$ and
$5\pi/12$) and at $\cos2\theta_2=0$ ($\theta_2=\pi/4$, where $D(k)$ is singular for every $k$); open circles mark
these points, where $\Wn$ is undefined. The filled marker is the angle pair of Theorem~\ref{thm:bdi}(c),
$(\theta_1,\theta_2)=(\pi/3,\pi/8)$, with $\min_k\smin(D(k))=0.129$. The curves are evaluated at 721 angles in (b) and
241 points of the path in (a), with 4096 momenta, and agree with the explicit $4\times4$ matrix $D(k)$ and with a
many-body evaluation of $D$ at eight angle pairs.}
\label{fig:schematic}
\end{widefigure}

\subsection*{Related work}\label{sec:related}
\emph{Green's-function invariants and their zeros.} Topological order parameters built from interacting Green's
functions \cite{WangQiZhang2010} and the topological Hamiltonian \cite{WangZhang2012,WangYan2013} reduce
interacting invariants to single-particle data. Gurarie \cite{Gurarie2011} identified zeros as a second way,
besides poles, for a Green's-function invariant to change, and raised the change-by-four question quoted above.
Manmana \emph{et al.}~\cite{Manmana2012} computed $\Nn$ for interacting dimerized chains and tied $\Nn$ modulo four to
the phase and to zero-energy edge states, using the bulk--boundary relation of Essin and Gurarie
\cite{EssinGurarie2011}, and noted that the invariant of the Fidkowski--Kitaev model takes two values in its single
phase. You \emph{et al.}~\cite{You2014} found windings $0$ and $8$ in the Fidkowski--Kitaev trivial phase at first
order in the hopping, separated by zeros, and Yoshida \emph{et al.}~\cite{Yoshida2014} found a topological Mott transition accompanied
by zeros of the single-electron Green's function. Zeros and their contribution to invariants have since been
studied in topological insulators without and with interactions \cite{MisawaYamaji2022,BlasonFabrizio2023}, at the
boundaries of Mott insulators \cite{Wagner2023}, in relation to St\v{r}eda's formula \cite{PeraltaGavensky2023}, in
an exactly solved fractionalized model \cite{Bollmann2024}, and in band representations of the topological
Hamiltonian \cite{Lessnich2021,Iraola2021}. Zhao \emph{et al.}~\cite{Zhao2023} and Setty \emph{et al.}~\cite{Setty2024} showed
that the invariant changes with the chemical potential at a fixed ground state. In Setty \emph{et al.}\ the
Hamiltonian changes by $-\mu N$ in the Hatsugai--Kohmoto model, which is non-local in real space, and $N_3$ passes
through windows where it is ill-defined; here the Hamiltonian is local, the change is a symmetric finite-depth local
dressing within one phase, the field is the elementary one, and both endpoints are zero-free.
\emph{Interacting classification.} Interactions reduce the free classification of class BDI chains from $\Z$ to
$\Z_8$ \cite{FidkowskiKitaev2010,FidkowskiKitaev2011,TurnerPollmannBerg2011}; reductions of this kind in other
classes and dimensions are treated in Ref.~\cite{Morimoto2015}.
\emph{The converse direction.} Pangburn and Gingras \cite{PangburnGingras2026} showed, in coupled spinful
SSH--Hubbard chains, that an interaction can trivialize the many-body ground state while the Green's-function
invariant stays fixed, because the Green's function probes only a few Fock sectors and misses the excitations
responsible for the transition; He \emph{et al.}~\cite{He2016} found, in two-dimensional quantum Monte Carlo, that
the Green's-function invariants do not change across interaction-driven topological transitions at which the
single-particle gap stays open. In both, the invariant does not change across a change of phase; here it changes
within one phase, between zero-free states. \emph{Field dependence and interpolating fields.} That zeros depend on the choice of field goes
back to Shamir \cite{Shamir1993} (App.~B), and Golterman and Shamir propose avoiding them by composite
interpolating fields \cite{GoltermanShamir2024,GoltermanShamir2025,GoltermanShamir2026}, in the context of
symmetric mass generation \cite{WangYou2022,RazamatTong2021,Tong2022,YouBenTovXu2014}. Relabelling which cell a
field belongs to shifts the BDI winding \cite{Manmana2012,Verresen2018}; all comparisons below are at a fixed cell
assignment. Xu and Xu \cite{XuXu2021} showed that Green's-function zeros of the elementary field persist after
symmetric mass generation trivializes a free topological state. \emph{Circuits.} K\"onig and Mitra
\cite{KoenigMitra2026} introduced Floquet Green's-function invariants for interacting Kitaev-like Floquet chains of
class BDI, in which symmetry-preserving interactions fold the free $\Z\times\Z$ classification to $\Z_8\times\Z_4$
and topological bands of zeros contribute to the invariant. There the circuit is the time evolution and the
Green's function is that of the driven system; here a finite-depth circuit dresses the static ground state of a
local Hamiltonian, and the Green's function is the equilibrium one of $UHU^\dagger$. The transfer identity of
Lemma~\ref{lem:transfer} is a one-line Heisenberg rewriting, and its phase half rests on the local-unitary
definition of phases \cite{ChenGuWen2010,ChenGuWen2011}, made explicit here by a constant-spectrum path.

\section{Setting and notation}\label{sec:setting}

\paragraph{Fields and Green's functions.}
We consider fermion chains with a unit cell (a supercell when a dressing has period larger than one), a
Hamiltonian $H$ with a unique gapped ground state $\psi$ of energy $E_0$, and a finite family $F=\{F_{x,i}\}$ of
local fermionic operators, labelled by a cell $x$ and an index $i$. The imaginary-frequency Green's function of $F$
and its Fourier transform are
\begin{equation}\label{eq:G}
\valigned{G_F(i\omega)_{(x,i),(y,j)} \vamp= -\int d\tau\, e^{i\omega\tau}\,
\langle\psi|\mathrm{T}_\tau\, F_{x,i}(\tau)\,F_{y,j}(0)^\dagger|\psi\rangle,\vsep
G_F(i\omega,k)_{ij}\vamp=\sum_r e^{ikr}\,G_F(i\omega)_{(0,i),(r,j)},}
\end{equation}
with $F(\tau)=e^{H\tau}Fe^{-H\tau}$ and $\mathrm{T}_\tau$ the (fermionic) time ordering. For Majorana fields,
$F^\dagger=F$, and at $\omega=0$ the spectral representation gives $G_F(0)=-(\mathcal K-\mathcal K^{T})$ with
$\mathcal K_{(x,i),(y,j)}=\langle F_{x,i}\psi|R\,|F_{y,j}\psi\rangle$ and $R=(H-E_0)^{-1}$ on the excited states.
Through $R$, $G_F(0)$ depends on the excitation spectrum of $H$ as well as on $\psi$, so it is a function of the
pair $(H,F)$; we write $G_F(\,\cdot\,;\psi,H)$ when the dependence matters. The elementary field $c$ is the family
of on-site Majorana (or fermion) operators of the model. A field family is \emph{zero-free} if $G_F(0,k)$ is
invertible for every $k$; a gap guarantees that it has no poles at $\omega=0$.

\paragraph{The BDI winding and its orientation.}
In class BDI with antiunitary $\T$, $\T^2=1$, realized as complex conjugation in a real basis, split each cell's
Majorana fields into $\T$-even fields $a$ and $\T$-odd fields $b$, and set $\alpha_{x,i}=a_{x,i}\psi$ and
$\beta_{y,j}=-i\,b_{y,j}\psi$, which are real vectors. Then $G_F(0)=-2i\begin{pmatrix}0&D\\-D^{T}&0\end{pmatrix}$ in
real space with $D_{(x,i),(y,j)}=\alpha_{x,i}^{T}R\,\beta_{y,j}$, and
$G_F(0,k)=-2i\begin{pmatrix}0&D(k)\\-D(k)^\dagger&0\end{pmatrix}$, where we fix the orientation
\begin{equation}\label{eq:orientation}
D(k)=\sum_r e^{ikr}D_{0,r},
\end{equation}
with $D_{0,r}$ the real block that pairs the $\T$-even fields of supercell $0$ with the $\T$-odd fields of
supercell $r$. Since the blocks $D_{0,r}$ are real, $\det D(-k)=\overline{\det D(k)}$, so $\det D(0)$ and $\det
D(\pi)$ are real. The winding $\Wn(F)$ is the winding number of $k\mapsto\det D(k)$ around the origin; it is
defined when $F$ is zero-free, which requires equal numbers of $\T$-even and $\T$-odd fields per cell, so that
$D(k)$ is square. (The even--even and odd--odd blocks of $G_F(0)$ vanish by $\T$; Appendix~\ref{app:transfer}.)
With this orientation and the labelling of Fidkowski and Kitaev \cite{FidkowskiKitaev2011}, the Kitaev sweet spot
$H=\sum_x i\,c'_x c_{x+1}$ has $\Wn=\nu=-1\equiv7 \pmod 8$, where $\nu$ is the $\Z_8$ index of the state. With the
opposite orientation $\Wn$ changes sign, and the congruence of Theorem~\ref{thm:clifford} reads $\Wn\equiv-\nu$.
We call a generator $K$ \emph{$\T$-odd} when $\T K\T^{-1}=-K$, so that $e^{i\theta K}$ commutes with $\T$, and a
field $\T$-odd when it changes sign under $\T$; the object makes clear which sense is meant.

\paragraph{Background: the interacting index, the free winding and the class-D sign.}
For a gapped BDI chain with a unique ground state, interacting or not, Fidkowski and Kitaev define an index
$\nu\in\Z_8$ from the projective action of $\T$ and fermion parity on the reduced density matrix of a half-chain
\cite{FidkowskiKitaev2011}: $\nu\bmod2$ records whether the half-chain ends in an odd number of Majorana modes, and
the remaining information records whether the projective $\T$ squares to $\pm1$ and whether it commutes with the
projective fermion parity (their Table~I). The index is constant along symmetric gapped paths, and the eight values are realized by stacks of
free dimer chains. In practice it can be read off from the symmetry action on the entanglement spectrum of a
matrix-product state \cite{TurnerPollmannBerg2011}, or from a partial time-reversal transformation
\cite{Shapourian2017}. For a free Hamiltonian $H=\tfrac i4\sum_{ij}A_{ij}\gamma_i\gamma_j$, $G(0)$ is proportional to
$A^{-1}$. Writing $B$ for the block of $A$ between the $\T$-even fields of cell $0$ and the $\T$-odd fields of cell
$r$, Fourier transformed as in Eq.~\eqref{eq:orientation}, one finds $D(k)\propto[B(-k)^{T}]^{-1}$, whose determinant
is proportional to $1/\overline{\det B(k)}$. So $\Wn$ is the winding of $\det B(k)$, the usual free winding in this
orientation; the sweet spot has $B(k)=-2e^{-ik}$. Along gapped free paths $G(0,k)$ has no zeros, so deforming a free
chain to a stack of dimer chains gives $\Wn\equiv\nu\pmod8$ for every gapped free chain. Finally, at $k=0$ and
$k=\pi$ the matrix $\tfrac i2G(0,k)=\bigl(\begin{smallmatrix}0&D\\-D^{T}&0\end{smallmatrix}\bigr)$ is real
antisymmetric, with Pfaffian $\pm\det D$ and a sign that depends only on the size of $D$, so
$\operatorname{sgn}[\det D(0)\det D(\pi)]$ is the product of its Pfaffian signs at the two time-reversal-invariant
momenta. This is Kitaev's class-D $\Z_2$ index \cite{Kitaev2001} evaluated on the
Green's function, the class-D sign below; it equals $(-1)^{\Wn}$ (Sec.~\ref{sec:mechanism}). Its many-body
counterpart, $\nu\bmod2$, is a property of the phase.

\paragraph{Cell assignment.}
$\Wn(F)$ also depends on which cell each field is assigned to: moving one field from cell $x$ to cell $x+\delta$
multiplies a row or column of $D(k)$ by $e^{\pm ik\delta}$ and shifts $\Wn$ by $\pm\delta$. We use the on-site
assignment throughout, except in Proposition~\ref{prop:zerofree}, which states which assignment it uses: with
supercells of $p$ sites, the fields on sites $px,\dots,px+p-1$ belong to supercell $x$.
Each comparison below is between two states at the same cell assignment and the same field family, so the changes
of $\Wn$ we report are not relabelling shifts.

\paragraph{Manmana's setting.}
For the spinful dimerized Peierls--Hubbard chain of Ref.~\cite{Manmana2012} at half filling, with sites $A_x,B_x$
in dimer $x$ and complex fermions $c_{i\sigma}$, $g(k)=G(0,k)$ is defined by Eq.~\eqref{eq:G} with
$F=\{c_{i\sigma}\}$, and
\begin{equation}
\vlines{\Nn=\int\frac{dk}{4\pi i}\,\operatorname{tr}\Sigma\,g^{-1}\partial_kg,\vsep \Sigma=\operatorname{diag}(1,-1)
\text{ on the sublattices},}
\end{equation}
is their Eq.~(3). It counts complex fermions, a factor two off the Majorana count. When the same-sublattice blocks
vanish, $\Nn$ is, up to a convention-dependent sign, the winding of $\det g_{AB}(k)$ (their Eq.~(8)); with SU(2),
$g$ is spin-diagonal and $\Nn$ is the sum of the two equal per-spin windings, hence even. As printed, Eqs.~(3) and~(8) of
Ref.~\cite{Manmana2012} differ by a sign; this does not affect $|\Nn|$, which is all our conclusions use.
Following Refs.~\cite{FidkowskiKitaev2010,FidkowskiKitaev2011,TurnerPollmannBerg2011}, Manmana \emph{et al.}\ take
the interacting classification of their charge-conserving chains to be $\Z_4$, labelled by $\Nn\bmod4$ (their
Sec.~I). Since $\Nn$ counts complex fermions, a residue of $\Nn$ modulo $4$ is a residue of the Majorana winding
modulo $8$, and since SU(2) makes $\Nn$ even, the only nonzero residue that occurs is $\Nn\equiv2$. They place the
chain in class BDI by its time-reversal and chiral symmetries, together with spin rotations (their Sec.~III);
Table~\ref{tab:symm} lists these symmetries, with the names used here. At full dimerization, the intra-dimer
arrangement of their Fig.~1 has $\Nn=0$ and no edge states. The inter-dimer arrangement of their Fig.~2 has
$\Nn=2$, and its open chain has spin-$\tfrac12$ boundary states and a degenerate ground state (their Sec.~III).

\begin{widetable}[t]
\centering
\caption{Symmetries of Manmana's setting \cite{Manmana2012} and the witnesses of Theorem~\ref{thm:manmana} that keep
them; equation numbers refer to Ref.~\cite{Manmana2012}. Here $c_j=c_{j\sigma}$ on site $j$, $(-1)^F$ is fermion
parity, so that $\Sig\propto P(-1)^F$, and U and A mark unitary and antiunitary
symmetries. A check mark means the symmetry was verified for that circuit (Appendix~\ref{app:manmana}). A bracketed
check mark means it follows from verified ones, because every gate is parity-even and so commutes with $(-1)^F$:
$\Theta$ in (a) from SU(2) and $\T$; $\Sig$ in (a) from $P$; $P$ in (b) from $\Sig$; $C$ in (b) from $\Sig$ and $\T$.
The symmetries that place the chain in class BDI, and so protect the $\Z_4$ of $\Nn$, are U(1), SU(2), $\T$ and the
chiral symmetry $C$; translation and bond inversion are not part of that class.}
\label{tab:symm}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l l c c c c@{}}
\toprule
Symmetry & Action & Type & Thm.~\ref{thm:manmana}(a) & (b) plain & (b) variant\\
\midrule
U(1) charge & $c_j\to e^{i\phi}c_j$ & U & \checkmark & \checkmark & \checkmark\\
SU(2) spin & $c_{j\sigma}\to u_{\sigma\sigma'}c_{j\sigma'}$ & U & \checkmark & \checkmark & \checkmark\\
Time reversal $\T$ & $K$, conjugation in the occupation basis & A & \checkmark & \checkmark & \checkmark\\
Kramers $\Theta$ & $e^{-i\pi S^y}K$ & A & (\checkmark) & \checkmark & \checkmark\\
Particle--hole $P$, Eq.~(17) & $c_j\to(-1)^jc_j^\dagger$ & U & \checkmark & (\checkmark) & (\checkmark)\\
$\Sig$, Eq.~(18) & $c_j\to-(-1)^jc_j^\dagger$ & U & (\checkmark) & \checkmark & \checkmark\\
Chiral $C=\Sig\T$ & $\propto P\T(-1)^F$ & A & \checkmark & (\checkmark) & (\checkmark)\\
Translation by one cell & & U & \checkmark & \checkmark & \checkmark\\
Bond-centred inversion & $A_x\leftrightarrow B_{-x}$ & U & broken & broken & \checkmark\\
\bottomrule
\end{tabular}
\end{widetable}

\paragraph{Symmetric dressings and phases.}
A \emph{dressing} is a finite-depth circuit $U$ of local gates, covariant under translation by a fixed number of
cells. It is \emph{symmetric} if every gate has the form $e^{i\theta K}$ with $K$ Hermitian, parity-even and
symmetric: $\T K\T^{-1}=-K$ for each antiunitary protecting symmetry $\T$ and $[K,g]=0$ for each unitary one $g$.
This is the only notion of symmetric dressing in this paper. The dressed field is $U^\dagger cU$. Two states are in
the same phase if they are joined by a symmetric gapped path, or by a finite-depth local unitary whose every gate is
symmetric in this sense \cite{ChenGuWen2010,ChenGuWen2011,FidkowskiKitaev2011}. For a symmetric dressing, scaling every angle,
$\theta\to t\theta$ with $t\in[0,1]$, gives a path $t\mapsto(U_t\psi,\,U_tHU_t^\dagger)$ of symmetric local
Hamiltonians with the spectrum of $H$, so $U\psi$ is in the phase of $\psi$ with no appeal to a general equivalence
theorem; no ancillas are stacked. Weaker readings do not suffice. Symmetry of the circuit as a whole is not enough:
entanglers of symmetry-protected phases commute with the symmetry as a whole and change the phase. Nor is gate-wise
commutation with the symmetries enough: under an antiunitary $\T$ a commuting parity-even gate is real orthogonal
in each parity sector, and one of determinant $-1$ is not connected to the identity through such gates, so it does
not come with a symmetric path. In class BDI the protecting symmetries are $\T$ and fermion parity. Translation
covariance, by one cell or, in witnesses (a) and (c) of Theorem~\ref{thm:bdi}, by three or four sites, is used only
to define $G(0,k)$; no statement relies on one-site translation as a protecting symmetry.

\paragraph{Cluster products, gate--cluster graphs and Clifford gates.}
A \emph{cluster product state} is the ground state $\psi=\bigotimes_c\Omega_c$ of $H=\sum_c h_c$, where the clusters
$c$ are disjoint finite sets of sites, translates of finitely many shapes, and each $h_c$ has the unique ground
state $\Omega_c$. The \emph{gate--cluster graph} of a dressing $U$ of $\psi$ has the gates of $U$ and the clusters as
vertices, with an edge whenever the support of a gate meets a cluster; its connected components are called
components of $U$. For a cluster with $n_e$ $\T$-even and $n_o$ $\T$-odd Majoranas we write $n_e,n_o$. A
\emph{stabilizer Hamiltonian} is a sum of commuting Hermitian Majorana monomials with a unique ground state, its
stabilizer state. A gate $e^{i\theta K}$ with $K$ a single Hermitian Majorana monomial ($K^2=1$) is at a
\emph{Clifford angle} if $\theta\in(\pi/4)\Z$; it then maps Majorana monomials to monomials. A \emph{$\T$-symmetric
free dimer state} is the unique joint eigenstate of disjoint commuting bilinears $i\,a_{x,i}b_{x+r_i,\pi(i)}$, with
$\pi$ a bijection, that pair every $\T$-even Majorana with a $\T$-odd one, translation-invariantly; the integers
$r_i$ are its \emph{dimer offsets}.

\section{Main results}\label{sec:main}

We state the results in the order of the argument: the transfer identity, which turns a dressing of the field into
a motion of the state; the witnesses in class BDI and in Manmana's setting, which show that the elementary-field
winding is a field-dependent winding; and the conditions under which it is invariant. Full proofs are in the
appendices.

\subsection{The transfer identity}

\begin{lemma}[Transfer identity]\label{lem:transfer}
For any unitary $U$, the Green's functions $G_{U^\dagger FU}(i\omega;\psi,H)$ and
$G_F(i\omega;U\psi,UHU^\dagger)$ agree entry by entry in real space.
If $H$ and $\psi$ are invariant under translation by the chosen supercell, $F$ is a covariant field family,
and $U$ commutes with that translation, then
\begin{equation}
G_{U^\dagger FU}(i\omega,k;\psi,H)=G_F(i\omega,k;U\psi,UHU^\dagger).
\end{equation}
If $U$ is a symmetric dressing, that is, a finite-depth local circuit whose every gate is $e^{i\theta K}$ with $K$
Hermitian, parity-even and symmetric (Sec.~\ref{sec:setting}), then $t\mapsto U_t$, with every angle scaled by
$t\in[0,1]$, is a symmetric path at constant spectrum, so $U\psi$ lies in the same phase as $\psi$, and changing the
field by $U$ is equivalent to moving the state within its phase.
\end{lemma}
The form of the gates is needed: a circuit that commutes with the symmetries only as a whole can change the phase,
as entanglers of symmetry-protected phases do, and a gate that merely commutes with an antiunitary $\T$ need not be
connected to the identity through symmetric gates (Sec.~\ref{sec:setting}).

\emph{Implications.} A Green's-function winding is a function of the Hamiltonian and the field, $(H,F)$: a
field-dependent winding. If it were a phase invariant for the elementary field, it would be invariant under every
symmetric dressing of the field. Each witness below is therefore a statement about states in one phase, not about
an unusual choice of operators.

\emph{Proof idea.} $(U^\dagger OU)(\tau)=U^\dagger e^{H'\tau}Oe^{-H'\tau}U$ with $H'=UHU^\dagger$; substitute
into the time-ordered correlator. The energies are unchanged. Since $U$ commutes with the symmetries and with
fermion parity, $U^\dagger FU$ carries the symmetry labels of $F$, which preserves the block form, and translation
covariance preserves the cell assignment. The phase statement follows from the constant-spectrum path, in the
local-unitary definition of phases \cite{ChenGuWen2010,ChenGuWen2011}. Full proof: Appendix~\ref{app:transfer}.

\subsection{The winding is not a phase invariant in class BDI}

\begin{theorem}[BDI witnesses]\label{thm:bdi}
In class BDI the elementary-field winding is not invariant modulo $8$, nor modulo $2$, under symmetric
finite-depth dressings of a zero-free state, with both Green's functions zero-free.
\begin{enumerate}
\item[(a)] \emph{Trivial phase, change $+1$.} In the Majorana chain with fields $c_x,c'_x$, $\T:c\mapsto c$,
$c'\mapsto-c'$, take the trivial state $\Omega$ of $H_0=\sum_x n_x$. Let $g_s=\exp(\tfrac{5\pi}{8}Q_s+\tfrac{3\pi}{8}B_s)$
with $Q_s=i\,c'_sc_{s+1}c'_{s+1}c'_{s+2}$ and $B_s=c_sc_{s+1}$, applied at $s\equiv0$ and then at $s\equiv1\pmod 3$.
This depth-two circuit is $\T$-symmetric, parity-even and invariant under translation by three sites. With
three-site cells, $\det D(K)=a_0+a_1e^{iK}$ exactly, with $a_0=-4.6803882465\times10^{-5}$ and
$a_1=-6.4227346475\times10^{-4}$ (decimal forms of the exact values in Appendix~\ref{app:bdi}), so $|a_1|>|a_0|$
and the winding goes from $0$ to $+1$, with both Green's functions zero-free. The dressed Hamiltonian $UH_0U^\dagger$
has the unique ground state $U\Omega$ with gap $1$.
\item[(b)] \emph{Every residue modulo $8$ in the trivial phase.} In the Fidkowski--Kitaev eight-chain model, each
cell $x$ carries eight $\T$-even Majoranas $a_{x,1},\dots,a_{x,8}$ and eight $\T$-odd Majoranas
$b_{x,1},\dots,b_{x,8}$, with $H_0=\sum_x[W_{\rm FK}(a_x)+W_{\rm FK}(b_x)]$ and $W_{\rm FK}$ the quartic interaction
of Ref.~\cite{FidkowskiKitaev2010}; its ground state $\psi_0$, the product of the unique cluster ground states, is
in the trivial phase. A single layer of commuting symmetric gates $\exp(i\theta K_{x,\alpha})$,
$K_{x,\alpha}=a_{x,\alpha}\,b_{x+s_\alpha,t_1}b_{x+s_\alpha,t_2}b_{x+s_\alpha,t_3}$ with integer offsets
$s_\alpha$ and $\{t_1,t_2,t_3\}=Q\setminus\{\alpha\}$, where $Q$ is the Fidkowski--Kitaev quartet $(1234)$ or
$(5678)$ containing $\alpha$, gives $\Wn=\sum_\alpha s_\alpha$ in closed form for $0<\theta<\pi/8$. There
$\min_k\smin(D(k))=|\sin8\theta|/56$ if some flavour's three quartet-mates share an offset and $\sin2\theta\cos^32\theta/14$
otherwise, so in all cases $\min_k\smin(D(k))\ge|\sin8\theta|/56$. So every residue modulo $8$ occurs in the
trivial phase. The ground state $\psi_0$ itself has $G_c\equiv0$; the comparison is between the zero-free states
dressed with offsets $0$ and $s$, joined by the symmetric dressing $U_sU_0^\dagger$.
\item[(c)] \emph{Inside the Kitaev phase, $-1\to-2$.} The two-layer, period-four dressing of the Kitaev sweet spot
with gates $c'_{4n+2}c_{4n+4}c'_{4n+4}c'_{4n+5}$ (angle $\theta_1$, applied first) and
$c'_{4n+1}c'_{4n+2}c_{4n+4}c'_{4n+4}$ (angle $\theta_2$) takes $\Wn$ from $-1$ to $-2$ exactly when
$|\tan2\theta_1\tan2\theta_2|>1$; at $(\theta_1,\theta_2)=(\pi/3,\pi/8)$, $\min_k\smin(D(k))=0.1294$.
\end{enumerate}
In each of (a)--(c) the gate path keeps the spectrum constant.
\end{theorem}

\emph{Implications.} Part (b) shows that even the winding modulo $8$, the reduction matched to the interacting
classification \cite{FidkowskiKitaev2010}, does not label the trivial phase, and parts (a) and (c) show that its
parity does not label the trivial or the Kitaev phase. The endpoint states are zero-free; zeros occur only in
between, as they must, since $\Wn$ is locally constant wherever $G(0,k)$ is zero-free. The comparison with You
\emph{et al.}~\cite{You2014} is one of symmetry. In their eight-chain model the interaction is invariant under an
SO(7) that acts irreducibly on the eight flavours, which forces the Green's function to be proportional to the
identity in flavour space, so its winding is a multiple of eight. The same argument applies to $D(k)$ whenever an
SO(7) acts in this way on both the $\T$-even and the $\T$-odd flavours. The gadget of (b) treats the flavours
unequally, through the quartets and the offsets $s_\alpha$, so the dressed chains with $\sum_\alpha s_\alpha\not\equiv0
\pmod8$ cannot keep such a symmetry; breaking it is what lets the winding take every residue.

\emph{Proof idea.} By Lemma~\ref{lem:transfer} it suffices to compute $G_c$ in the dressed state. The gates rotate
an elementary field into a composite with the same symmetry labels (for example $i\,bbb$ in a Fidkowski--Kitaev
cluster), which on the state pairs with an elementary field of the opposite type in another cluster; the
one-particle part of the dressed family becomes a contraction with a winding. In (b),
$U^\dagger a_{x,\alpha}U=\cos2\theta\,a_{x,\alpha}+i\sin2\theta\,b_{x+s_\alpha,t_1}b_{x+s_\alpha,t_2}b_{x+s_\alpha,t_3}$,
and on the cluster ground state the triple acts as $\pm b_{x+s_\alpha,\alpha}$, so the pairing of $a_{x,\alpha}$ moves
to cell $x+s_\alpha$. Section~\ref{sec:mechanism} carries out (c). Because the reference states are products and
the circuits have finite depth, each matrix element of $D$ is computed exactly on a finite window that holds the
light cones of both fields. Full proofs, closed forms and the exact certificate: Appendix~\ref{app:bdi}.

\begin{corollary}[The Green's-function class-D sign]\label{cor:classD}
The sign $\operatorname{sgn}[\det D(0)\det D(\pi)]=(-1)^{\Wn}$, the product of the Pfaffian signs of $\tfrac i2G_c(0,k)$ at
$k=0$ and $k=\pi$ (Sec.~\ref{sec:setting}), is not constant on a phase: it is $+1$ before and $-1$ after the
dressing of Theorem~\ref{thm:bdi}(a) in the trivial phase, and $-1$ before and $+1$ after that of
Theorem~\ref{thm:bdi}(c) in the Kitaev phase. The many-body class-D index $\nu\bmod2$ is the same at both ends of
each dressing, since the ends lie in one phase.
\end{corollary}
\emph{Proof.} The values are those of Appendix~\ref{app:bdi}: in (a), $\det D=1$ before the dressing and
$\det D(0)=a_0+a_1<0<a_0-a_1=\det D(\pi)$ after it; in (c), $\det D(0)\det D(\pi)=-\tilde c^{\,6}(\tilde c^{\,2}-\tilde
s^{\,2})$, which is negative at the sweet spot and positive at the witness angles. \qed

\subsection{Manmana's setting: \texorpdfstring{$N_1$}{N1} modulo 4 does not label the phase}

\begin{theorem}[Peierls--Hubbard witnesses]\label{thm:manmana}
Consider the spinful dimerized Peierls--Hubbard setting of Ref.~\cite{Manmana2012} at full dimerization (Hubbard
dimers $(A_x,B_x)$ in the intra-dimer arrangement, Hubbard interaction $U_H$, half filling), with
$n_i=\sum_\sigma n_{i\sigma}$, and the symmetries of Table~\ref{tab:symm}.
\begin{enumerate}
\item[(a)] Take $U_H=2$ and intra-dimer hopping $H_{\rm hop}=-\sum(c^\dagger_Ac_B+\mathrm{h.c.})$. On a bond $(i,j)$
joining opposite sublattices let $T^-_{ij}=\sum_\sigma(c^\dagger_{i\sigma}c_{j\sigma}-\mathrm{h.c.})$,
$O_1=(n_i+n_j-2)T^-_{ij}$ and $O_2=\{n_i-n_j,T^-_{ij}\}$. The two-layer bond circuit of gates
$\exp(\tfrac\pi4O_1+\tfrac\pi{12}O_2)$, first on the intra-dimer bonds $(A_x,B_x)$ and then on the inter-dimer bonds
$(B_x,A_{x+1})$, preserves U(1), SU(2), $\T=K$, the particle--hole symmetry $P$ of Eq.~(17) of
Ref.~\cite{Manmana2012}, the chiral symmetry $C$, and translation by one cell, hence every symmetry of
Table~\ref{tab:symm} except inversion. It gives $g_{AB}(k)=(g_0+g_1e^{-ik}+g_2e^{-2ik})\otimes\1_{\rm
spin}$ with coefficients in $\mathbb Q(\sqrt3)$, and $\Nn$ goes from $0$ to $2$, zero-free. The dressed open chain is
unitarily equivalent to decoupled dimers, so it has a unique gapped ground state and no zero-energy edge states.
This dressing breaks bond inversion. With the opposite hopping sign the gate sign must be flipped, since
$c_B\to-c_B$ flips $O_1$ and $O_2$.
\item[(b)] The one-layer gadget of disjoint gates generated by the operators
$K_x=i\sum_\sigma(c^\dagger_{A_x\sigma}\Lambda_{B_{x+1}\sigma}-\mathrm{h.c.})$, with
$\Lambda_{B\sigma}=c_{B\sigma}(n_{B,-\sigma}-\tfrac12)$, keeps U(1), SU(2), $\T$, Kramers time reversal $\Theta$,
$\Sig$ and translation by one cell, hence every symmetry of Table~\ref{tab:symm} except inversion; adding the
mirrored term $i\sum_\sigma(c^\dagger_{B\sigma}\Lambda_{A\sigma}-\mathrm{h.c.})$ also keeps bond-centred inversion.
At
$U_H=1333/111$, $t_d=1$, the inversion-symmetric variant at $\tan\theta=18/7$ and the plain gadget at
$e^{i\theta/2}=(105+208i)/233$ each take $\Nn$ from $0$ to $\pm2$ with a zero-free Green's function, in exact
rational arithmetic. The dressed open chain is unitarily equivalent to decoupled dimers, with a unique gapped
ground state and no zero-energy states.
\end{enumerate}
\end{theorem}

The exact points in (b) are not isolated: in double-precision numerics $|\Nn|=2$ also holds for the plain gadget at
all sampled $\theta\in[1.86,2.8]$ at $U_H=12$, at $\theta\in\{1.9,2.2,2.65\}$ at $U_H=20$ and for
$\theta\in[2.05,2.60]$ at $U_H=8$, and for the variant at $\theta\in\{1.2,1.4\}$ at $U_H=12$ (Appendix~\ref{app:manmana}).
\IfFileExists{figures/fig3.pdf}{Figure~\ref{fig:manmana} shows the sign test along $\theta$ at $U_H=12$.}{}

\emph{Implications.} The dressed chains lie in the phase of the intra-dimer arrangement, with a unique ground state
that keeps the symmetries of Table~\ref{tab:symm} (bond inversion only in the variant of (b)), yet their winding $\Nn=2$ is that of the inter-dimer
arrangement. So $\Nn$ modulo $4$ does not label the phase as a general statement, including under bond inversion.
Manmana \emph{et al.}\ infer that $\Nn\equiv1,2,3\pmod4$ forces zero-energy edge states from the Essin--Gurarie
identity \cite{EssinGurarie2011} for the change of $\Nn$ across a boundary (Eq.~(11) of Ref.~\cite{Manmana2012}).
That inference requires that the change not be carried by Green's-function zeros at the boundary. The identity
itself still holds in the dressed open chain, where it is satisfied by such boundary zeros rather than by
zero-energy states (Appendix~\ref{app:mm-edge}). The results do not contradict the phase diagram of
Ref.~\cite{Manmana2012} for their Eq.~(15). In our reading, they realize in gapped, symmetric chains with a unique
ground state the scenario behind Gurarie's earlier doubt about the change-by-four rule \cite{Gurarie2011}.

\emph{Proof idea.} The gate $\Lambda=c(n_{-\sigma}-\tfrac12)$ on a half-filled site is a composite with the
elementary field's symmetry labels. On the dimer state it pairs across dimers, and the sign test
$v(0)<0<v(\pi)$ per spin, for the real quadratic $v(k)=g_{AB}(k)$ per spin, certifies $|\Nn|=2$. Exactness follows
from the gates' minimal polynomials and the rational dimer spectrum at $U_H=1333/111$. Full constructions and
certificates: Appendix~\ref{app:manmana}.

\IfFileExists{figures/fig3.pdf}{%
\begin{widefigure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3.pdf}
\caption{The $\Lambda$-gadgets of Theorem~\ref{thm:manmana}(b) on the fully dimerized Peierls--Hubbard chain of
Ref.~\cite{Manmana2012} (intra-dimer hopping $t_d=1$, $U_H=12$, half filling, dimers $(A_x,B_x)$). Solid:
$v(0)$; dashed: $v(\pi)$, where $v(k)=\sum_{r=0}^{2}v(r)e^{-ikr}$ is the per-spin off-diagonal block
$g_{AB}(k)$ of the dressed elementary Green's function at $\omega=0$, against the gate angle $\theta$, for (a)~the
plain gadget and (b)~the inversion-symmetric variant. In the shaded windows $v(0)<0<v(\pi)$. Since $v$ is a real
polynomial of degree two in $e^{-ik}$, this sign condition gives exactly one zero inside the unit circle and none
on it for each spin, so $|\Nn|=2$. Outside the windows the sign test does not determine $|\Nn|$; at $\theta=0$
the field is undressed and $\Nn=0$. The window edges, $\theta=1.8519$ and $2.8005$ in (a) and $\theta=1.0521$ and
$1.4162$ in (b), are the angles where $v(\pi)=0$. Diamonds: exact rational values at $U_H=1333/111$ and the angles
of Theorem~\ref{thm:manmana}(b), $e^{i\theta/2}=(105+208i)/233$ ($\theta\approx2.2066$) in (a) and $\tan\theta=18/7$
($\theta\approx1.1999$) in (b). The curves are double-precision evaluations at 145 angles per panel on a ring of
three dimers, which gives the infinite-chain $v(r)$ exactly (Appendix~\ref{app:manmana}).}
\label{fig:manmana}
\end{widefigure}}{}

\subsection{When the winding is invariant}

\begin{proposition}[Sufficient conditions for invariance]\label{prop:P012}
\leavevmode
\begin{enumerate}
\item[(P0)] Gaussian finite-depth dressings symmetric under $\T$ (in the spinful setting, under U(1), $\T$ and
$\Sig$, or under the chiral $\Sig\T$ alone) preserve $\Wn$ exactly, for any state. Under the unitary $\Sig$ alone
they need not.
\item[(P1)] On a zero-free cluster product state, symmetric finite-depth dressings whose gate--cluster graph has
only finite components preserve $\Wn$ exactly, provided the dressed Green's function is zero-free.
\item[(P2)] Two such finite-component dressings of the same BDI cluster product state differ in $\Wn$ by a multiple
of $8$, provided both dressed Green's functions are zero-free, because a cluster with a unique $\T$-symmetric
ground state has $n_e-n_o\equiv0\pmod 8$.
\end{enumerate}
\end{proposition}

\emph{Implications.} For a symmetric dressing to change the winding, it needs interactions (P0), and, when the
reference is a cluster product state, a gate--cluster graph with an infinite component (P1). An infinite component
is necessary, not sufficient: the Fidkowski--Kitaev gadget with $s=(1,-1,0^6)$ keeps $\Wn=0$. These are sufficient
conditions for invariance, not a characterization.

\emph{Proof idea.} For Gaussian $U$, $\T$-symmetry forces each quadratic generator to pair Majoranas of equal
$\T$-parity, so $U^\dagger a=O_ea$ and $U^\dagger b=O_ob$ with real orthogonal, local $O_e,O_o$. Then
$D'(k)=\hat o_e(k)D(k)\hat o_o(k)^\dagger$, and each layer of disjoint blocks has a symbol with $k$-independent
determinant, so $\Wn$ is unchanged. For (P1) the dressed state is a product over the finite components. For a
cluster product state $D(k)=\Lambda_e(k)^*d\,\Lambda_o(k)$ with $\Lambda=\operatorname{diag}(e^{ikR})$ and $d$
block-diagonal over clusters, where $R_f$ is the cell offset of field $f$ in its cluster; invertibility forces every
block to be square, and then $\Wn=\sum_oR_o-\sum_eR_e$. A component is a union of clusters each with $n_e=n_o$, so
the sum is the same before and after the dressing. For (P2) the clusters need not be balanced: the difference of
the two windings is a sum over clusters of integer shifts of reference cells times $n_o-n_e$, and $n_o-n_e\equiv0\pmod8$
by the zero-dimensional $\Z_8$ structure of Ref.~\cite{FidkowskiKitaev2011} (Sec.~VI.A). Full proofs: Appendix~\ref{app:invariance}.

\begin{theorem}[Clifford obstruction]\label{thm:clifford}
Use the orientation~\eqref{eq:orientation}. Work on a ring of $L$ supercells, with $L$ much larger than the range
of the circuit below. Let $H$ be a $\T$-symmetric sum of commuting Hermitian Majorana-monomial stabilizers with a
unique ground state $\psi$, and let $U$ be a circuit, invariant under translation by one supercell, of gates
$\exp(i\theta K)$, each $K$ a single Hermitian, parity-even, $\T$-odd Majorana monomial and $\theta\in(\pi/4)\Z$.
Then the dressed elementary Green's function $G_{U^\dagger cU}$ is zero-free if and only if $U\psi$ is a
$\T$-symmetric free dimer state; in that case $\Wn(U^\dagger cU)=\sum_ir_i\equiv\nu(U\psi)=\nu(\psi)\pmod 8$, with
$r_i$ the dimer offsets of $U\psi$.
\end{theorem}
The infinite-volume formulation is not written out here. With the opposite orientation the congruence reads
$\Wn\equiv-\nu$.

\emph{Implications.} At Clifford angles the elementary-field winding of a zero-free dressed stabilizer state equals
the $\Z_8$ index modulo $8$. A witness of a change not divisible by $8$, built from single-monomial gates on a
stabilizer state, therefore needs a non-Clifford angle. Those of Theorem~\ref{thm:bdi} comply: in (a) each gate's
generator is a sum of two monomials, in (b) $0<\theta<\pi/8$, and in (c) $(\theta_1,\theta_2)=(\pi/3,\pi/8)$. The
theorem says nothing about the generic case in which the dressed Green's function has zeros. Steps 1--3 of the
proof (Appendix~\ref{app:inv-p3}) use only that $U$ maps monomials to monomials up to phases and commutes with $\T$
and with fermion parity, and step 4 uses a symmetric path from the identity to $U$; whether the statement extends to
general $\T$-symmetric Clifford circuits is open (Sec.~\ref{sec:discussion}).

\emph{Proof idea.} Clifford monomial gates map each elementary field to a monomial up to a phase, so each entry of
$D$ is nonzero only when two of these monomials have equal syndrome. Two dressed fields of the same $\T$-parity anticommute, so
their product $iM_iM_{i'}$ is Hermitian and $\T$-odd; equal syndromes would make its expectation $\pm1$, which
$\T$ forbids. Hence $D$ is a partial permutation, and zero-freeness makes it a full one: $U\psi$ is a free dimer
state, and $\det D(k)=\operatorname{sgn}(\pi)\prod_ic_ie^{ikr_i}$ winds $\sum_ir_i$ times. The bridge
$\nu(U\psi)=\nu(\psi)$ is the invariance of the $\Z_8$ index along the symmetric gapped path $t\mapsto
U_tHU_t^\dagger$ \cite{FidkowskiKitaev2011}, and the dimer state's index is computed from its $n_e$ $\T$-even and
$n_o$ $\T$-odd dangling Majoranas at a cut, with $n_e-n_o=\sum_ir_i$; Ref.~\cite{FidkowskiKitaev2011} (Sec.~VI and
Table~I) carries out this computation for the positive case, and the other cases are the same computation. Full
proof: Appendix~\ref{app:invariance}.

\begin{lemma}[Single-chain monomials]\label{lem:M}
In a single Majorana chain (one $\T$-even and one $\T$-odd Majorana per cell), no Hermitian, parity-even, $\T$-odd
Majorana monomial has pairwise-commuting one-cell translates. So no layer of one-cell translates of a single
monomial is a commuting symmetric layer. This does not exclude circuits whose layers are not individually one-cell
translation-invariant.
\end{lemma}
\begin{remark}
The $\T$-odd hypothesis is needed: $K=c_0c_1c'_0c'_1$ is Hermitian, parity-even and $\T$-even, and its one-cell
translates commute.
\end{remark}
Lemma~\ref{lem:M} rules out the simplest period-one form of Theorem~\ref{thm:bdi}(c), a commuting layer of one-cell
translates of a single monomial gate; our Kitaev witness has period four. The lemma is an algebraic statement about
monomials; for comparison, Hsieh, Hal\'asz and Grover proved Lieb--Schultz--Mattis-type
degeneracies for translation-invariant Majorana arrays with an odd number of Majoranas per cell \cite{Hsieh2016}.
The proof, a parity count of the overlaps of $K$ with its translates, is in Appendix~\ref{app:invariance}.

\subsection{Zero-free composite fields in every phase with a product ground state}

\begin{proposition}[Zero-free field sets for product states]\label{prop:zerofree}
Let $H$ be a lattice Majorana (BDI) Hamiltonian whose unique ground state is a product $\bigotimes_c\Omega_c$ of
definite-parity cluster states tiling a unit cell. For the fields $F=\{|v_n\rangle\langle\Omega_c|\pm\mathrm{h.c.}\}$,
with $v_n$ spanning the opposite-parity sector,
$G_F(0,k)=-2i\begin{pmatrix}0&D(k)\\-D(k)^\dagger&0\end{pmatrix}$ with $D(k)$ positive definite for every $k$. So
$G_F$ is invertible on the whole Brillouin zone, whichever phase $H$ is in. In the cluster-adapted cell assignment,
in which all fields of a cluster are assigned to one cell, $\Wn(F)=0$; other assignments shift $\Wn(F)$ by the
relabelling offset, and only zero-freeness is independent of the assignment.
\end{proposition}

\emph{Implications.} The existence of a zero-free set of interpolating fields does not by itself discriminate
phases. Golterman and Shamir argue that the propagator zeros that replace the mirror poles in a
symmetric-mass-generation phase should be kinematical singularities, conjecture that the interactions bind
opposite-chirality composite states, and conclude that ``the propagator zeros can then be avoided by choosing an
appropriate set of interpolating fields that contains both elementary and composite fields''
\cite{GoltermanShamir2025}. A complete zero-free set then lets them apply general constraints on a chiral fermion
spectrum, through a generalized no-go theorem. Proposition~\ref{prop:zerofree} does not test that argument. It
shows that, for one-dimensional Majorana chains with a product ground state, zero-free composite sets exist in
every phase, the Kitaev and Fidkowski--Kitaev fixed points included, so that in these chains their existence carries
no information about the phase. The fields are adapted to the state, and the value $\Wn(F)=0$
reflects the cell assignment: at the Kitaev sweet spot the construction returns the elementary fields $c_{x+1}$ and
$-c'_x$, and $\Wn(F)=0$ is then the relabelling of $\Wn=-1$ to $0$ by assigning both to one cell. Whether $F$ is
complete in their sense is not addressed here. Their footnote~3 excludes Majorana fermions, so this is the Majorana
analogue of their setting rather than an instance. The statement concerns the bulk Green's function of a
translation-invariant chain; it says nothing about zeros at a boundary or interface, such as those of
Appendix~\ref{app:mm-edge}. That zeros depend on the field set is in Shamir \cite{Shamir1993} (App.~B); the
two-site-cluster mechanism appears in Manmana \emph{et al.}~\cite{Manmana2012} (Sec.~III), and relabelling shifts of
the BDI winding in Verresen, Jones and Pollmann \cite{Verresen2018}.

\emph{Proof idea.} The $\T$-even field $|v_n\rangle\langle\Omega_c|+\mathrm{h.c.}$ and the $\T$-odd field
$i(|v_n\rangle\langle\Omega_c|-\mathrm{h.c.})$ create the same vector $v_n\otimes\Omega_{\rm rest}$ from the ground
state, so the vectors $\alpha_n$ and $\beta_n$ of Sec.~\ref{sec:setting} coincide and $D=(\alpha_m^TR\,\alpha_n)$ is
the Gram matrix of the positive operator $R$ on their span. Its symbol $D(k)$ is therefore positive definite at every $k$, and its
determinant is positive, with winding zero. Full proof: Appendix~\ref{app:zerofree}.

\section{Mechanism: the Kitaev chain}\label{sec:mechanism}

We now follow Theorem~\ref{thm:bdi}(c) through on the Kitaev chain. The example contains each step of the
general mechanism: a field that no Gaussian dressing can move, a symmetric quartic gate that rotates it into a
composite, a relay that pairs the composite across supercells, and a zero of $G(0,k)$ at a time-reversal-invariant
momentum along the gate path.

\paragraph{The sweet spot.}
The ground state $\psi$ of $H=\sum_x i\,c'_xc_{x+1}$ is a product of bond states, each pairing the $\T$-odd
Majorana $c'_x$ with the $\T$-even Majorana $c_{x+1}$ of the next site. With on-site cells the only nonzero block
pairs $c_0$ with $c'_{-1}$, so $D(k)=-e^{-ik}/2$ and $\Wn=-1=\nu$; the smallest singular value is $1/2$.

\paragraph{Gaussian dressings cannot move it.}
A quadratic generator $i\gamma\gamma'$ is symmetric, $\T(i\gamma\gamma')\T^{-1}=-i\gamma\gamma'$, only when the
Majoranas $\gamma$ and $\gamma'$ have the same $\T$-parity. A symmetric Gaussian dressing therefore rotates $c$'s among $c$'s
and $c'$'s among $c'$'s by real orthogonal finite-depth matrices, whose symbols have $k$-independent determinants:
$\det D(k)$ is multiplied by a constant and $\Wn=-1$ stays (Proposition~\ref{prop:P012}, P0).

\paragraph{The relay.}
Use supercells of four sites and two layers of disjoint gates,
\begin{equation}
\begin{aligned}
g_1(n)&=c'_{4n+2}c_{4n+4}c'_{4n+4}c'_{4n+5}&&(\text{angle }\theta_1,\text{ applied first}),\\
g_2(n)&=c'_{4n+1}c'_{4n+2}c_{4n+4}c'_{4n+4}&&(\text{angle }\theta_2),
\end{aligned}
\end{equation}
with $U=\prod_n e^{i\theta_2g_2(n)}\prod_n e^{i\theta_1g_1(n)}$. Each gate is a Hermitian monomial with one $\T$-even
and three $\T$-odd Majoranas, so $\T g\T^{-1}=-g$ and every $e^{i\theta g}$ commutes with $\T$ and with fermion
parity. With $M_n=c'_{4n+2}c_{4n+4}c'_{4n+4}$,
\begin{equation}\label{eq:relay}
\begin{aligned}
\vamp U^\dagger c'_{4n+1}U={}\varx\cos2\theta_1\cos2\theta_2\,c'_{4n+1}\vnlq+\sin2\theta_1\sin2\theta_2\,c'_{4n+5}\\
\varq+i\left(\cos2\theta_1\sin2\theta_2\,M_n-\sin2\theta_1\cos2\theta_2\,M_{n-1}\right).
\end{aligned}
\end{equation}
The composite $iM_n$ is Hermitian, fermion-odd and $\T$-odd, so it carries the symmetry labels of $c'$. The two
layers act as a relay: in Eq.~\eqref{eq:relay} the second-layer gate $g_2(n)$ rotates $c'_{4n+1}$ into the composite
$iM_n$, and the first-layer gate $g_1(n)=M_nc'_{4n+5}$ rotates $iM_n$ into $c'_{4n+5}$. A fraction
$\sin2\theta_1\sin2\theta_2$ of the one-particle weight of $c'_{4n+1}$ is thereby carried one supercell to the right,
with no compensating move of any $\T$-even field. Let $\tilde c=-\tfrac12\cos2\theta_1\cos2\theta_2$ and $\tilde
s=-\tfrac12\sin2\theta_1\sin2\theta_2$. The $4\times4$ symbol $D(K)$ of the dressed fields, at supercell momentum $K$,
has four entries $\tilde c$, one per site, from the sweet spot's bonds, the one that crosses a supercell boundary
carrying $e^{-iK}$, and a single further entry $\tilde s e^{-iK}$ from the relayed weight, which pairs $c_{4n+2}$ with
the dressed $c'_{4n-3}$ of the previous supercell. All other entries vanish.

\begin{widetable}[t]
\centering
\caption{Dressed fields of supercell $n$ for the Kitaev relay, written as Majorana monomials, with the bonds each
term flips on the sweet spot, labelled $j$ for bond $4n+j$ (bond $x$ pairs $c'_x$ with $c_{x+1}$). Coefficients are
products of $\cos2\theta_\ell$ and $\sin2\theta_\ell$; only those of the one-bond terms enter $D$. The dressed
$c'_{4n+1}$ is Eq.~\eqref{eq:relay}, with $M_n=c'_{4n+2}c_{4n+4}c'_{4n+4}$; the composites of the other fields are
products of three or five Majoranas from the gate supports.}
\label{tab:relay}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l l l l@{}}
\toprule
Dressed field & $\T$-parity & One-bond terms (bond) & Composite terms (bonds flipped)\\
\midrule
$c_{4n+1},\,c_{4n+2},\,c_{4n+3}$ & even & themselves ($0$, $1$, $2$) & none\\
$c_{4n+4}$ & even & $\cos2\theta_1\cos2\theta_2\,c_{4n+4}$ ($3$) & $\{2,4,5\}$, $\{1,2,4\}$, $\{-2,-1,0,2,4\}$\\
$c'_{4n+1}$ & odd & $\cos2\theta_1\cos2\theta_2\,c'_{4n+1}$ ($1$), $\sin2\theta_1\sin2\theta_2\,c'_{4n+5}$ ($5$) & $\{2,3,4\}$, $\{-2,-1,0\}$\\
$c'_{4n+2}$ & odd & $\cos2\theta_1\cos2\theta_2\,c'_{4n+2}$ ($2$) & $\{3,4,5\}$, $\{1,3,4\}$, $\{-2,-1,0,3,4\}$\\
$c'_{4n+3}$ & odd & itself ($3$) & none\\
$c'_{4n+4}$ & odd & $\cos2\theta_1\cos2\theta_2\,c'_{4n+4}$ ($4$) & $\{2,3,5\}$, $\{1,2,3\}$, $\{-2,-1,0,2,3\}$\\
\bottomrule
\end{tabular}
\end{widetable}

The entries follow from a bookkeeping of flipped bonds, Table~\ref{tab:relay}. Each dressed field is a sum of at
most four Majorana monomials. Write $S_x=i\,c'_xc_{x+1}$ for the bond operators, whose common eigenstate is $\psi$. A
monomial applied to $\psi$ gives, up to a phase, the state in which exactly the bonds it anticommutes with are
flipped: $c_y$ flips bond $y-1$ and $c'_y$ flips bond $y$. So a $\T$-even term and a $\T$-odd term contribute to
$D$ only if they flip the same set of bonds, up to translation by a multiple of four, and a pair that flips $m$
bonds contributes the product of their coefficients times $\pm1/(2m)$. The composite terms flip three or five bonds,
and no $\T$-even composite flips the same set as a $\T$-odd one: the three-bond sets $\{1,3,4\}$ and $\{2,4,5\}$
differ by a shift of one, as do $\{1,2,4\}$ and $\{2,3,5\}$, and the five-bond sets end in different pairs. Only the
one-bond terms pair. Bond $4n+1$ pairs $c_{4n+2}$ with the term $\cos2\theta_1\cos2\theta_2\,c'_{4n+1}$, giving
$\tilde c$, and with the relayed term $\sin2\theta_1\sin2\theta_2\,c'_{4n+1}$ of the dressed $c'_{4n-3}$, giving
$\tilde se^{-iK}$; bonds $4n+2$ and $4n+3$ give the entries $\tilde c$ of $c_{4n+3}$ and $c_{4n+4}$, and bond $4n$,
which crosses the supercell boundary, gives $\tilde ce^{-iK}$ for $c_{4n+1}$. Hence
\begin{equation}\label{eq:detD}
\vlines{\det D(K)=-\tilde c^{\,3}e^{-iK}\bigl(\tilde c+\tilde s e^{-iK}\bigr),\vsep
\Wn=-1-\bigl[\,|\tilde s|>|\tilde c|\,\bigr],}
\end{equation}
where $[\cdot]$ is $1$ if the condition holds and $0$ otherwise. The factor $e^{-iK}$ is the sweet spot's winding;
the bracket adds one more turn when the relayed weight dominates, which happens exactly when
$|\tan2\theta_1\tan2\theta_2|>1$. The gate--cluster graph shows why both layers are needed: the first layer alone
joins the bonds $4n+2,\dots,4n+5$ into finite blocks, and at $\theta_2=0$ indeed $\tilde s=0$ and $\Wn=-1$ wherever $D$ is zero-free; the second
layer links consecutive blocks into one infinite component, as Proposition~\ref{prop:P012} requires.

\paragraph{Where the winding changes.}
By Eq.~\eqref{eq:detD}, $\det D(K)$ vanishes only if $\tilde c=0$, or if $|\tilde s|=|\tilde c|$; in the second case
the zero sits at $e^{-iK}=-\tilde c/\tilde s=\pm1$, a time-reversal-invariant momentum. The real values at those
momenta satisfy
\begin{equation}
\det D(0)\,\det D(\pi)=-\tilde c^{\,6}\bigl(\tilde c^{\,2}-\tilde s^{\,2}\bigr),
\end{equation}
which is negative at the sweet spot and positive once $|\tilde s|>|\tilde c|$; at $(\pi/3,\pi/8)$,
$\det D(0)=+7.15\times10^{-4}$ and $\det D(\pi)=+2.67\times10^{-3}$. This is the general rule in class BDI. Since
$\det D(-k)=\overline{\det D(k)}$, the curve $k\mapsto\det D(k)$ is symmetric about the real axis, so its winding is
the change of $\arg\det D$ over $[0,\pi]$ divided by $\pi$, which is odd exactly when $\det D(0)\det D(\pi)<0$.
Along a gapped symmetric path $\det D$ is continuous, and $\Wn$ can change only where it vanishes. A transversal sign
change at one time-reversal-invariant momentum changes $\Wn$ by $\pm1$, while zeros away from those momenta come in
mirror pairs and change $\Wn$ by $\pm2$. A change of the parity of $\Wn$ therefore needs a Green's-function zero at
$k=0$ or $k=\pi$ together with a sign change of the real determinant there.

Figure~\ref{fig:schematic}(a) follows a two-leg path from the sweet spot. On the first leg, $\theta_1$ goes from $0$
to $\pi/3$ at $\theta_2=0$; then $\tilde s=0$ and $\Wn=-1$ throughout, except at $\theta_1=\pi/4$, where $\tilde c=0$
and $D(K)=0$ for every $K$. On the second leg, $\theta_2$ goes from $0$ to $\pi/8$ at $\theta_1=\pi/3$, and the
parity change happens once, at $\theta_2=\pi/12$ and $K=0$ (Figs.~\ref{fig:schematic} and~\ref{fig:mechanism}). The
endpoints are zero-free; the zeros exist only in between. The relay is also consistent with
Theorem~\ref{thm:clifford}: at $\theta_1=\theta_2=\pi/2$, $\tilde s=0$ and $\Wn=-1$, and at any $\theta_i=\pi/4$,
$\tilde c=0$ and $D(K)$ is singular for every $K$.

\paragraph{No separate gap check.}
Along the path, $H_\theta=U_\theta HU_\theta^\dagger$ is unitarily equivalent to $H$, so its spectrum, its gap and
its unique ground state $U_\theta\psi$ are those of the sweet spot for every $\theta$, in any geometry in which the
circuit is defined, including open chains with the gates that fit. A finite-size exact-diagonalization or DMRG
check of the gap would only confirm this identity. The zero at $\theta_2=\pi/12$ is therefore not a phase
transition, and neither is the total zero at $\theta_1=\pi/4$: each is a property of the field $c$ in the state
$U_\theta\psi$, and by Lemma~\ref{lem:transfer} equally of the dressed field $U_\theta^\dagger cU_\theta$ in $\psi$.

\begin{widefigure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2.pdf}
\caption{How the winding changes along the relay path of Fig.~\ref{fig:schematic} (Sec.~\ref{sec:mechanism}). The curve
$k\mapsto\det D(k)$, $k$ from $0$ to $2\pi$, of the elementary field in the dressed state $U\psi$ at
$\theta_1=\pi/3$ and (a)~$\theta_2=\pi/16$, with $\Wn=-1$; (b)~$\theta_2=\pi/12$, where the curve passes through
the origin at $k=0$; (c)~$\theta_2=\pi/8$, with $\Wn=-2$. Arrows give the direction of increasing $k$, and the
winding counts signed turns about the origin ($+$). Here the blocks $D_{0,r}$ are real, so $\det D(-k)=\overline{\det
D(k)}$: each curve is symmetric about the real axis, $\det D(0)$ (filled circle) and $\det D(\pi)$ (open square)
are real, and $\operatorname{sgn}[\det D(0)\det D(\pi)]=(-1)^{\Wn}$. A change of $\Wn$ by an odd amount therefore
needs a zero of $\det D$ at $k=0$ or $k=\pi$; on this path it occurs at $k=0$. Closed form as in
Fig.~\ref{fig:schematic}, evaluated at 1441 momenta per curve; values are scaled by $10^3$.}
\label{fig:mechanism}
\end{widefigure}

\section{Discussion and open questions}\label{sec:discussion}

\paragraph{Relation to prior work.}
That a Green's-function winding can change through zeros, or under a change of the Hamiltonian, without a phase
transition is known \cite{Gurarie2011,Manmana2012,You2014,Zhao2023,Setty2024}, as is the converse, a fixed winding
across a change of phase \cite{PangburnGingras2026,He2016}. Gurarie established that zeros can change the invariant
without zero-energy excitations, and asked why the BDI invariant should change by four rather than by one
\cite{Gurarie2011}; our witnesses realize changes by one and by two in gapped chains with a unique symmetric ground
state. Manmana \emph{et al.} noted that the invariants need not correspond simply to phases \cite{Manmana2012}; we
show that $\Nn$ modulo four does not label the phase, even between zero-free states and with bond inversion kept,
and that their edge-state inference does not apply when boundary zeros carry the Essin--Gurarie identity. Manmana
\emph{et al.}\ and You \emph{et al.}\ found two values of the invariant, differing by eight in Majorana units, in one
trivial phase of the eight-chain model, the latter at first order in the hopping \cite{Manmana2012,You2014}; the
SO(7) symmetry of that model forces such steps to be multiples of eight. With flavour-asymmetric dressings we reach
every residue modulo eight, between endpoints that are zero-free exactly. Zhao \emph{et al.}\ and Setty \emph{et al.}\ changed the chemical potential at a
fixed ground state \cite{Zhao2023,Setty2024}; we keep the local Hamiltonian's spectrum fixed and change the state
within its phase by a symmetric finite-depth dressing. Pangburn and Gingras and He \emph{et al.}\ found the winding
unchanged across a change of phase \cite{PangburnGingras2026,He2016}; together with our results, neither a change nor
the absence of a change of the elementary-field winding settles whether the phase changes. K\"onig and Mitra
\cite{KoenigMitra2026} work with Floquet circuits, where the circuit is the dynamics; our circuits are dressings of a
static ground state. What the present results add is that symmetric finite-depth local dressings with zero-free
endpoints can change the BDI winding by one and the winding in Manmana's setting by two. This rules out every
nontrivial modular reduction as a phase label in BDI and rules out reduction modulo four in Manmana's setting.
We also give sufficient conditions for invariance. Along the gate paths above, the winding changes at a zero, in agreement
with the homotopy invariance of the winding along gapped paths with an invertible $G(0,k)$
\cite{Gurarie2011,WangZhang2012}.

\paragraph{Genericity and robustness.}
The witness Hamiltonians $UHU^\dagger$ are engineered: each is a unitary rotation of a fixed-point Hamiltonian, and
its terms are many-body. By direct expansion in Majorana monomials, $UHU^\dagger$ for the Kitaev relay is a sum of
translates of terms with at most six Majorana operators (three-body) on at most seven consecutive sites, and for
witness (a) of terms with at most eight (four-body) on at most six consecutive sites; for the Fidkowski--Kitaev
gadget with $s=e_1$ the terms have up to ten Majorana operators on two neighbouring cells. In the Peierls--Hubbard
witnesses the light cone of the gates confines each dressed term to at most four sites, within four consecutive
sites for Theorem~\ref{thm:manmana}(a) and six for (b). No two-body model with the same behaviour is given here;
whether one exists along a physically motivated path is open. The witnesses are not fine-tuned, however. Wherever
$G(0,k)$ is zero-free the winding is locally constant: if a perturbation moves $D(k)$ by less than
$\min_k\smin(D(k))$, uniformly in $k$, the straight-line interpolation stays invertible and $\Wn$ cannot change. So
each witness persists on an open set of gate angles, by continuity of $D(k)$ in the angles; the set is explicit for
(b) ($0<\theta<\pi/8$) and (c) ($|\tan2\theta_1\tan2\theta_2|>1$), and for Theorem~\ref{thm:manmana}(b) the
windows of Fig.~\ref{fig:manmana} show it in double-precision numerics. The same holds
under any symmetric perturbation of $UHU^\dagger$ that moves $D(k)$ by less than its margin: $0.129$ for (c),
against $0.5$ before the dressing, and $0.168$ for Theorem~\ref{thm:manmana}(a). Witness (a) is the most delicate.
Its dressed elementary field keeps little single-particle weight, $|\det D(K)|\le|a_0|+|a_1|\approx6.9\times10^{-4}$
against $1$ before the dressing, and along the scaled gate path its winding changes between $t=0.96$ and $0.97$, so
it lies near the edge of its window; the margin $|a_1|-|a_0|\approx6.0\times10^{-4}$ nevertheless holds in exact arithmetic (Appendix~\ref{app:bdi-ce1}).

\paragraph{What survives for numerics.}
A practitioner who computes the elementary-field winding of a ground state, by DMRG, quantum Monte Carlo or
dynamical mean-field theory, may still conclude the following. The value is unchanged by any symmetric Gaussian
finite-depth dressing of the state (P0), so single-particle basis changes of that kind cannot move it. If the state
is zero-free and is reached from a zero-free cluster product state by a dressing with finite gate--cluster
components, the winding equals that of the product state, and two such states differ by a multiple of eight (P1,
P2). If the state is a zero-free Clifford monomial dressing of a stabilizer state, the winding equals the
Fidkowski--Kitaev index modulo eight (Theorem~\ref{thm:clifford}). Outside these hypotheses, two computed windings
that differ do not by themselves show that the states lie in different phases, even when both Green's functions are
zero-free, and equal windings do not show that they lie in the same phase \cite{PangburnGingras2026,He2016}. The
same holds for the class-D sign $\operatorname{sgn}[\det D(0)\det D(\pi)]$ (Corollary~\ref{cor:classD}). A change
of the winding along a parameter path still requires a zero of $G(0,k)$, and an odd change requires a zero at a
time-reversal-invariant momentum (Sec.~\ref{sec:mechanism}); our witnesses show that such zeros occur inside a phase
at constant spectrum. The phase label has to come from a many-body index of the state, such as the
Fidkowski--Kitaev $\Z_8$ index \cite{FidkowskiKitaev2011}, which can be computed from the entanglement spectrum of a
matrix-product state \cite{TurnerPollmannBerg2011} or from a partial time-reversal transformation
\cite{Shapourian2017}.

\paragraph{Symmetric mass generation and Luttinger surfaces.}
In symmetric mass generation, interactions gap out fermions while keeping a symmetry that forbids every quadratic
mass term \cite{WangYou2022,RazamatTong2021,Tong2022}; the Fidkowski--Kitaev interaction does this for eight
Majorana chains \cite{FidkowskiKitaev2010}. Several works describe zeros of the elementary-fermion Green's function as a characteristic feature of a
symmetric-mass-generation phase. Wang and You write that ``one of the characteristic features of the SMG phase is
that, the fermion Green's function [\dots] should have a zero'', which provides ``a key diagnosis of the SMG phase''
\cite{WangYou2022} (Sec.~V\,A), and Zeng \emph{et al.}\ call such a zero ``a key aspect of the SMG insulator''
\cite{Zeng2024}. In the bulk of one-dimensional chains of class BDI this does not hold as a property of the phase.
The trivial phase of the eight-chain model, which the Fidkowski--Kitaev interaction reaches from eight Kitaev
chains by symmetric mass generation, contains states whose elementary-field Green's functions are zero-free, with
every winding $\Wn=\sum_\alpha s_\alpha$, including $0$ and $8$ (Theorem~\ref{thm:bdi}(b)). This sharpens earlier
observations that the invariant takes two values inside one phase of this kind: Manmana \emph{et al.}\ note that in
the Fidkowski--Kitaev model ``the topological invariant [\dots] is either 0 or 4, even though it has only one
phase'' \cite{Manmana2012} (Sec.~V, in complex-fermion units), and You \emph{et al.}\ find $0$ and $8$ in one phase
at first order in the hopping \cite{You2014} (Fig.~1(a)). It does not touch where those works place the zeros.
Wang and You draw them on the line on which a symmetry forbids the dimerization mass \cite{WangYou2022} (Fig.~6),
and You \emph{et al.}\ and Manmana \emph{et al.}\ find them on the corresponding lines of their models
\cite{You2014,Manmana2012}. On our gapped paths each change in winding occurs at a zero. Our dressed witnesses with $\sum_\alpha s_\alpha\not\equiv0\pmod8$ break the SO(7) flavour symmetry that,
together with translation, enforces the zeros on that line (Theorem~\ref{thm:bdi} and its implications), so they
lie in the trivial phase off that locus. They bear on the reading of zeros as a diagnostic of the phase, not on
the locus itself. Statements about 2+1-dimensional Dirac fermions
\cite{SlagleYouXu2015,YouHeXuVishwanath2018} are outside our scope, as are zeros at boundaries, such as those left
at the end of a trivialized topological superconductor \cite{XuXu2021} and those that carry the Essin--Gurarie
identity in Appendix~\ref{app:mm-edge}, the zeros that Luttinger's theorem requires in Fermi-surface symmetric mass
generation \cite{LuZengYou2023}, and the chiral mirror sectors of lattice chiral gauge theories
\cite{GoltermanShamir2024,GoltermanShamir2025,GoltermanShamir2026}.

Golterman and Shamir argue that the zeros of a symmetric-mass-generation phase are kinematical and can be avoided by
a complete set of interpolating fields that includes composite fields \cite{GoltermanShamir2025}. In the chains
studied here, Lemma~\ref{lem:transfer} makes a choice of field set within the symmetric dressings equivalent to a
choice of state within the phase, and Proposition~\ref{prop:zerofree} shows that a zero-free set exists for every
product ground state, whatever its phase, the Fidkowski--Kitaev cluster state included. In these chains the
existence of such a set therefore cannot by itself separate a symmetric-mass-generation phase from a trivial one.
The zero set of $G(0,k)$, the one-dimensional analogue of a Luttinger surface, is likewise not fixed by the phase:
along our gate paths zeros appear at a time-reversal-invariant momentum and disappear again at constant spectrum
(Sec.~\ref{sec:mechanism}), so their location, like the winding, is a property of the field in the state.

\paragraph{Open questions.}
(i) The Clifford obstruction says nothing about the generic case in which the dressed Green's function has zeros;
whether some weaker statement survives there is open. (ii) Whether Theorem~\ref{thm:clifford} extends from products
of single-monomial gates to general $\T$-symmetric, parity-even Clifford circuits is open; the random circuit
searches of Appendix~\ref{app:inv-p3} did not cover circuits whose gate translates overlap. (iii)
Lemma~\ref{lem:M} excludes period-one witnesses built from layers of one-cell translates of a monomial in a single
Majorana chain; whether a period-one single-chain witness exists, with non-monomial generators or with layers that
are not individually one-cell invariant, is open. (iv) Whether the reduction modulo $8$ in
Theorem~\ref{thm:clifford} can be removed, that is, whether zero-free Clifford dressings of one state can realize
windings that differ by eight, is open. (v) In Manmana's spinful setting we do not know whether finite-component
dressings of a dimer product state preserve $\Nn$ modulo four, the analogue of (P2). (vi) Whether every integer
winding occurs between zero-free states in every BDI phase, and whether the effect occurs for two-body Hamiltonians
along physically motivated paths, is open. (vii) Higher dimensions, where the relevant invariants are the higher
windings such as $N_3$, are not treated here.
\begin{acknowledgments}
This research received no external funding.%
\end{acknowledgments}
\ifprb\par\medskip\fi
The author declares no competing interests.
\ifprb\par\medskip\fi

\section*{Data availability}
The code and data that support the findings of this article are openly available~\cite{PeiCodeII}.

\appendix

\section{Proof of the transfer identity}\label{app:transfer}

This appendix proves Lemma~\ref{lem:transfer}, records the zero-frequency form of $G_F$ that the later appendices
compute, and states the symmetry conditions under which a dressing keeps the block form of Sec.~\ref{sec:setting}
and the cell assignment.

\paragraph{Zero-frequency form.}
Let $\psi$ be the unique ground state of $H$, with energy $E_0$, and let $R=Q(H-E_0)^{-1}Q$ with
$Q=1-|\psi\rangle\langle\psi|$. For Hermitian (Majorana) fields $F_i$, which are fermion-odd so that
$F_i\psi\perp\psi$, the Lehmann representation at $\omega=0$ reads
\begin{equation}\label{eq:app-lehmann}
G_F(0)_{ij}=-\bigl(K_{ij}-K_{ji}\bigr),\qquad K_{ij}=\langle F_i\psi|R|F_j\psi\rangle .
\end{equation}
In class BDI, work in a basis in which $\T$ is complex conjugation and $H$ and $\psi$ are real. A $\T$-even field
$O^e_i$ is then a real matrix and a $\T$-odd field $O^o_j$ an imaginary one, so $a_i=O^e_i\psi$ and $b_j=-iO^o_j\psi$
are real vectors. The even--even and odd--odd blocks of $K$ are real symmetric and drop out
of~\eqref{eq:app-lehmann}, and
\begin{equation}\label{eq:app-D}
G_F(0)=-2i\begin{pmatrix}0&D\\-D^{T}&0\end{pmatrix},\qquad D_{ij}=a_i^{T}R\,b_j .
\end{equation}
Fourier transforming with the orientation~\eqref{eq:orientation}, $D_{0,r}$ is the block of~\eqref{eq:app-D} between
the $\T$-even fields of supercell $0$ and the $\T$-odd fields of supercell $r$. Two calibrations are used below: the
trivial chain $H_0=\sum_xn_x$ has $D=1$ per site, and the Kitaev sweet spot $H=\sum_xi\,c'_xc_{x+1}$ has
$D(k)=-e^{-ik}/2$, so $\Wn=-1$.

\begin{proof}[Proof of Lemma~\ref{lem:transfer}]
Let $H'=UHU^\dagger$. Its eigenpairs are $(E_n,U|n\rangle)$, where $(E_n,|n\rangle)$ are those of $H$, and its ground
state is $U\psi$. Every matrix element in the Lehmann sum for $G_F(i\omega;U\psi,H')$ has the form
$\langle U\psi|F_i|Un\rangle=\langle\psi|U^\dagger F_iU|n\rangle$, with the same energy denominators $E_n-E_0$ as
for $H$. So the Lehmann sums for $G_F(i\omega;U\psi,H')$ and $G_{U^\dagger FU}(i\omega;\psi,H)$ agree term by term.
Equivalently, in imaginary time, $(U^\dagger OU)(\tau)=e^{H\tau}U^\dagger OUe^{-H\tau}=U^\dagger
(e^{H'\tau}Oe^{-H'\tau})U$ for every operator $O$, and inserting this into the time-ordered correlator gives the
identity. It holds entry by entry in real space for every unitary $U$. When $U$ is covariant under translation by the
supercell, both sides are translation-invariant and the identity passes to $G(i\omega,k)$ with the same cell
assignment. For the second sentence, take $U$ to be a symmetric dressing in the sense of Sec.~\ref{sec:setting}:
every gate is $e^{i\theta K}$ with $K$ Hermitian, parity-even and symmetric. The constant-spectrum path below then
joins $\psi$ to $U\psi$ through symmetric gapped Hamiltonians, and $U\psi$ is joined to $\psi$ by a finite-depth
local unitary with symmetric gates, the definition of a phase used there \cite{ChenGuWen2010,ChenGuWen2011}. Every
witness of this paper is of this form.
\end{proof}

\paragraph{Symmetry conditions.}
Suppose $U$ commutes with every protecting symmetry $g$, unitary or antiunitary, and with fermion parity. Then
$H'$ and $U\psi$ are $g$-invariant, and $U^\dagger OU$ carries the symmetry labels of $O$. This fixes the block
form~\eqref{eq:app-D} for the dressed family, and translation covariance of $U$ preserves the cell assignment.

\paragraph{Constant-spectrum paths.}
Suppose moreover that every gate of $U$ has the form $e^{i\theta K}$ with $K$ symmetric, i.e.\ $\T K\T^{-1}=-K$ for
each antiunitary $\T$ and $[K,g]=0$ for each unitary $g$. Let $U_t$ be the circuit with every gate angle multiplied
by $t\in[0,1]$. Each $e^{it\theta K}$ commutes with every symmetry, so $t\mapsto(U_t\psi,\,U_tHU_t^\dagger)$ is a
path of symmetric local Hamiltonians, of uniformly bounded range, with the spectrum of $H$ and unique ground state
$U_t\psi$. It joins $\psi$ to $U\psi$ at the gap of $H$, so $U\psi$ is in the phase of $\psi$ without appeal to the
general equivalence of Ref.~\cite{ChenGuWen2010}. Every witness in Appendices~\ref{app:bdi} and~\ref{app:manmana} is
of this kind. Since the dressings are exact unitary equivalences, the gap and the uniqueness of the ground state are
preserved exactly; no finite-size check of the dressed spectrum is needed. The form of the gates matters: a gate
that only commutes with an antiunitary $\T$ is real orthogonal in each parity sector, and if its determinant there is
$-1$ it is not joined to the identity through such gates, so no symmetric path of this kind need exist.

\section{BDI constructions and their verification}\label{app:bdi}

We give the three BDI witnesses of Theorem~\ref{thm:bdi} in turn: the depth-two circuit of part~(a) with its exact
determinant, the Fidkowski--Kitaev gadget of part~(b) with its closed form, and the Kitaev relay of part~(c). In each
case Lemma~\ref{lem:transfer} reduces the claim to a computation of $G_c$ in the dressed state, and the
constant-spectrum path of Appendix~\ref{app:transfer} places the dressed state in the phase of the reference.

\subsection{Trivial phase: the depth-two circuit (Theorem~\ref{thm:bdi}(a))}\label{app:bdi-ce1}

\paragraph{Conventions.}
Each site carries a complex fermion $f_x$, with $c_x=f_x+f_x^\dagger$ ($\T$-even) and $c'_x=-i(f_x-f_x^\dagger)$
($\T$-odd), so $n_x=f_x^\dagger f_x=(1+ic_xc'_x)/2$. Time reversal $\T$ is complex conjugation in the Jordan--Wigner
occupation basis, $\T c\T^{-1}=c$ and $\T c'\T^{-1}=-c'$, which is the time reversal of
Ref.~\cite{FidkowskiKitaev2011}. The reference state $\Omega$ is the vacuum of the $f_x$ and $H_0=\sum_xn_x$ has
spectrum $\{0,1,2,\dots\}$, so $\Omega$ is unique with gap $1$. Before dressing $D=1$ per site and $\Wn=0$.

\paragraph{The circuit.}
On sites $(s,s+1,s+2)$ put $Q_s=i\,c'_sc_{s+1}c'_{s+1}c'_{s+2}=(2n_{s+1}-1)\,c'_sc'_{s+2}$ and $B_s=c_sc_{s+1}$.
Both are real and antisymmetric in the occupation basis, $Q_s^2=B_s^2=-1$, and $\{Q_s,B_s\}=0$, since they share
the single Majorana $c_{s+1}$. Hence, with $\vartheta=\pi\sqrt{34}/8$,
\begin{equation}
\vlines{g_s=\exp\!\bigl(\tfrac{5\pi}{8}Q_s+\tfrac{3\pi}{8}B_s\bigr)=\alpha+\sigma\,(5Q_s+3B_s),\vsep
\alpha=\cos\vartheta,\quad\sigma=\frac{\sin\vartheta}{\sqrt{34}},}
\end{equation}
with $\alpha=-0.6586424147802249030\dots$ and $\sigma=0.1290451550532596659\dots$; note
$\alpha^2+34\sigma^2=1$. The circuit is $U=L_2L_1$ with $L_1=\prod_{s\equiv0\,(3)}g_s$ and
$L_2=\prod_{s\equiv1\,(3)}g_s$. Gates within a layer have disjoint supports and commute, so $U$ has depth two, and
$U^\dagger c_xU$ is supported on six sites. Each $g_s$ is real orthogonal, so it commutes with $\T$; $Q_s$ and $B_s$
are parity-even. The circuit is not Gaussian, since $Q_s$ is quartic. It is invariant under translation by three
sites only: the dressed $D$ depends on $x\bmod 3$, so a one-site $G(0,k)$ is undefined. We use the three-site cells
$X=\{3X+1,3X+2,3X+3\}$, with six elementary fields per cell, so $D(K)$ is $3\times3$. The determinant $\det D(K)$
does not depend on how sites are grouped into cells: moving a site to the next cell multiplies its $c$-row by
$e^{-iK}$ and its $c'$-column by $e^{iK}$.

\paragraph{Exact determinant.}
Because $\Omega$ is a product state, $H_0$ is diagonal and $U$ has finite depth, each entry of $D$ vanishes unless
the backward light cones of its two fields overlap, and is computed exactly on the window holding both light cones.
In the orientation~\eqref{eq:orientation}, $D(K)=D^{(0)}+e^{iK}D^{(1)}+e^{-iK}D^{(-1)}$; all other offsets vanish
by support. Only the third row of $D^{(1)}$ is nonzero, and $D^{(-1)}$ has rank one, supported on its first two
rows. Every entry is a polynomial in $(\alpha,\sigma)$ with rational coefficients, reduced by
$\alpha^2=1-34\sigma^2$ and divided by the energies of the intermediate states. The exact computation gives
$\det D(K)=a_0+a_1e^{iK}$, every other Laurent coefficient vanishing identically, with
\begin{widedisplay}%
\begin{align}
a_0={}&1-\tfrac{400}{3}\,\sigma^{2}+\tfrac{10000}{9}\,\sigma^{4}+\tfrac{5763200}{9}\,\sigma^{6}\nonumber\\
&-\tfrac{256160800}{9}\,\sigma^{8}-\tfrac{3969808000}{9}\,\sigma^{10}+\tfrac{440416352000}{9}\,\sigma^{12}-\tfrac{5957746240000}{9}\,\sigma^{14}\nonumber\\
&-\tfrac{105316037120000}{9}\,\sigma^{16}+320903641600000\,\sigma^{18}-1938624947200000\,\sigma^{20}+36000\,\alpha\sigma^{5}\nonumber\\
&-4024000\,\alpha\sigma^{7}+70880000\,\alpha\sigma^{9}+7986880000\,\alpha\sigma^{11}-334208000000\,\alpha\sigma^{13}\nonumber\\
&-57408000000\,\alpha\sigma^{15}+157700160000000\,\alpha\sigma^{17}-1727896320000000\,\alpha\sigma^{19},\\
a_1={}&-2000\,\sigma^{4}+\tfrac{1204000}{3}\,\sigma^{6}-30600000\,\sigma^{8}+\tfrac{3072400000}{3}\,\sigma^{10}\nonumber\\
&-10585600000\,\sigma^{12}-\tfrac{104864000000}{3}\,\sigma^{14}-7677984000000\,\sigma^{16}+297758400000000\,\sigma^{18}\nonumber\\
&-2496960000000000\,\sigma^{20}+3600\,\alpha\sigma^{5}-\tfrac{3800000}{3}\,\alpha\sigma^{7}+148840000\,\alpha\sigma^{9}\nonumber\\
&-\tfrac{23053280000}{3}\,\alpha\sigma^{11}+158513600000\,\alpha\sigma^{13}+\tfrac{1338524800000}{3}\,\alpha\sigma^{15}-61256160000000\,\alpha\sigma^{17}\nonumber\\
&+627504000000000\,\alpha\sigma^{19}.
\end{align}
\end{widedisplay}
Evaluated with 60-digit arithmetic, $a_0=-4.68038824649970367673926907\times10^{-5}$ and
$a_1=-6.42273464750042026751072523\times10^{-4}$. The entries were reproduced in three independent ways, by the
closed-form gate on twelve sites, by dense exponentiation of the generator on nine sites, and in exact arithmetic,
with agreement to $10^{-14}$. A separate code evaluated the full open chain of fifteen sites with sparse operators,
and the dressed system through $H'=UH_0U^\dagger$ inverted by MINRES; they agree with the window method to
$3.8\times10^{-15}$ and $4.7\times10^{-15}$, respectively.

\paragraph{Certificate.}
For every $K$, $|\det D(K)|\ge|a_1|-|a_0|=5.9547\times10^{-4}>0$, so the dressed elementary Green's function is
zero-free. The only zero of $a_0+a_1z$ is $z_*=-a_0/a_1=-0.07287$, inside the unit disk, and there is no pole, so
$\Wn=+1$. (Under the opposite orientation $\Wn=-1$.) The dressed Hamiltonian $UH_0U^\dagger$ has the spectrum of
$H_0$, with unique ground state $U\Omega$ and gap exactly $1$. At the endpoint $\det D(0)=a_0+a_1<0<a_0-a_1=\det
D(\pi)$, while before dressing $\det D=1$ at both momenta.

\paragraph{Along the gate path.}
Along $U(t)=\prod\exp\bigl(t(\tfrac{5\pi}{8}Q_s+\tfrac{3\pi}{8}B_s)\bigr)$ the gap stays $1$, so no pole can
appear. The winding jumps from $0$ to $1$ between $t=0.96$ and $t=0.97$, where $|a_0|$ falls below $|a_1|$: a
Green's-function zero crosses $|z|=1$, at the time-reversal-invariant momentum where $\det D$ changes sign. As
controls, the circuits built from $Q$ alone and from $B$ alone both give $\Wn=0$.

\subsection{Every residue modulo 8: the Fidkowski--Kitaev gadget (Theorem~\ref{thm:bdi}(b))}\label{app:bdi-fk}

\paragraph{Model.}
The cell $x$ is $(A_x,B_x)$, where $A_x$ carries eight $\T$-even Majoranas $a_{x,1},\dots,a_{x,8}$ and $B_x$ eight
$\T$-odd Majoranas $b_{x,1},\dots,b_{x,8}$; these are the eight chains of
Refs.~\cite{FidkowskiKitaev2010,You2014}. The Hamiltonian is $H_0=\sum_x[W(a_x)+W(b_x)]$, where $W$ is the quartic
interaction of Ref.~\cite{FidkowskiKitaev2010}: a signed sum of the $14$ quartic monomials whose flavour quartets
form a Steiner system $S(3,4,8)$, so that every triple of flavours lies in exactly one quartet. The quartets
$(1234)$ and $(5678)$ are among them. We use the same sign convention for $W$ on $A$ and on $B$. Each cluster has
spectrum $-14$ ($\times1$), $0$ ($\times8$), $2$ ($\times7$). Its unique ground state $e$ is a stabilizer state
whose only nonzero monomial expectation values are those of $\emptyset$, the $14$ quartets and the octet, and
single-Majorana excitations cost $14$, so $R=1/14$ on them. The ground state $\psi_0$ of $H_0$ is the product of
the cluster ground states. It is a product state, hence in the trivial phase, and $G_c\equiv0$ there, since no
cluster contains both a $\T$-even and a $\T$-odd elementary field.

\paragraph{Gates.}
For each flavour $\alpha$ let $Q(\alpha)$ be whichever of $(1234)$ and $(5678)$ contains $\alpha$, and let
$\{t_1,t_2,t_3\}=Q(\alpha)\setminus\{\alpha\}$ be its three quartet-mates. Fix integer offsets $s_\alpha$ and put
\begin{equation}
\vlines{K_{x,\alpha}=a_{x,\alpha}\,b_{y,t_1}b_{y,t_2}b_{y,t_3},\qquad y=x+s_\alpha,\vsep
U_s(\theta)=\prod_{x,\alpha}e^{i\theta K_{x,\alpha}} .}
\end{equation}
Each $K_{x,\alpha}$ is a product of four distinct Majoranas, so $K^\dagger=K$ and $K^2=1$. It has one $\T$-even and
three $\T$-odd factors, so $\T K\T^{-1}=-K$ and $\T e^{i\theta K}\T^{-1}=e^{i\theta K}$; it is parity-even. Two gates
share either no Majorana (different $y$ or different quartet) or two (same $y$ and quartet, with triples
$Q\setminus\alpha$ and $Q\setminus\beta$), so all gates commute. Thus $U_s(\theta)$ is a single layer of commuting
gates, equivalently a bounded number of disjoint-support layers (up to four gates share Majoranas per $(y,Q)$),
invariant under translation by one cell. The constant-spectrum path of Appendix~\ref{app:transfer} needs only
commuting symmetric gates.

\paragraph{Dressed fields.}
The field $a_{x,\alpha}$ anticommutes only with $K_{x,\alpha}$, and $b_{y,\beta}$ anticommutes exactly with the three
gates $K_{y-s_\alpha,\alpha}$, $\alpha\in Q(\beta)\setminus\{\beta\}$. Hence
\begin{align}
U^\dagger a_{x,\alpha}U&=\cos2\theta\,a_{x,\alpha}+i\sin2\theta\,b_{y,t_1}b_{y,t_2}b_{y,t_3},\\
U^\dagger b_{y,\beta}U&=b_{y,\beta}\prod_{\alpha\in Q(\beta)\setminus\{\beta\}}\bigl(\cos2\theta+i\sin2\theta\,
K_{y-s_\alpha,\alpha}\bigr).
\end{align}
The composite $i\,b_{t_1}b_{t_2}b_{t_3}$ is $\T$-even, like $a_\alpha$. On the cluster ground state,
$b_{t_1}b_{t_2}b_{t_3}e=\pm b_\alpha e$, because $b_Q e=\pm e$. So the gate moves the pairing of $a_{x,\alpha}$ onto
the elementary $\T$-odd field $b_{y,\alpha}$ of the cluster $B_{x+s_\alpha}$.

\paragraph{Closed form.}
In $D_{ij}(r)$, which pairs the dressed $a_{0,i}$ with the dressed $b_{r,j}$, exactly two terms survive.
\begin{itemize}
\item The composite $i\sin2\theta\,b_{s_i,Q\setminus i}$ in the dressed $a_{0,i}$ pairs with the term
$\cos^32\theta\,b_{s_i,i}$ of the dressed $b_{s_i,i}$, since $b_{Q\setminus i}b_i=\pm b_Q$. This gives magnitude
$b=\sin2\theta\cos^32\theta/14$ at $r=s_i$. By the Steiner property, $i$ is the only flavour that closes
$Q\setminus i$ into a quartet.
\item The term $\cos2\theta\,a_{0,i}$ pairs with the term $(i\sin2\theta)^3\,b_iK_uK_vK_w$ of the dressed $b_{r,i}$,
where $\{u,v,w\}$ are the mates of $i$. Its $A$-part is $a_ia_ua_va_w=\pm a_Q$ and its $B$-part is proportional to
$1$. The four $a$'s must lie in one $A$ cluster, so this term exists only if $s_u=s_v=s_w=:s'_i$, and then it has
magnitude $a=\sin^32\theta\cos2\theta/14$ at $r=s'_i$.
\end{itemize}
Every other product leaves a lone Majorana or a lone bilinear in some cluster, so $D$ is diagonal:
\begin{widedisplay}%
\begin{equation}\label{eq:app-fk}
D_{\alpha\alpha}(k)=\begin{cases}\pm\bigl(b\,e^{iks_\alpha}-a\,e^{iks'_\alpha}\bigr)&\text{if the three quartet-mates
of $\alpha$ share a common offset $s'_\alpha$},\\ \pm b\,e^{iks_\alpha}&\text{otherwise}.\end{cases}
\end{equation}
\end{widedisplay}
The relative minus sign uses the same quartet-sign convention on $A$ and $B$; with mismatched conventions $b+a$
appears instead. For $s=e_1$, for example, $D_{11}(k)=-a+be^{ik}$, $|D_{\alpha\alpha}|=b$ for $\alpha=2,3,4$, and
$|D_{\alpha\alpha}|=b-a$ for $\alpha=5,\dots,8$.

\paragraph{Winding and singular-value bound.}
For $0<\theta<\pi/8$ we have $a/b=\tan^22\theta<1$, so $b>a>0$, each $D_{\alpha\alpha}$ winds $s_\alpha$ times,
and
\begin{equation}
\Wn=\sum_\alpha s_\alpha .
\end{equation}
Since $b-a=\sin2\theta\cos2\theta\cos4\theta/14=\sin8\theta/56$, the case split of~\eqref{eq:app-fk} gives
$\min_k\smin(D(k))=|\sin8\theta|/56$ if some $\alpha$ has its three quartet-mates at a common offset, and
$\min_k\smin(D(k))=\sin2\theta\cos^32\theta/14$ otherwise. In all cases $\min_k\smin(D(k))\ge|\sin8\theta|/56>0$.
The bound is not an equality in general: for $s=(1,1,0,0\,|\,1,1,0,0)$ at $\theta=0.05$, $\smin=7.024616\times10^{-3}$
against $\sin8\theta/56=6.953899\times10^{-3}$. For $\pi/8<\theta<\pi/4$, $D_{\alpha\alpha}$ winds $s'_\alpha$ times
wherever the mates share an offset.

\paragraph{Comparison within the trivial phase.}
With $s=0$, $U_0\psi_0$ is zero-free with $\Wn=0$. For any $s$, the dressing $U_sU_0^\dagger$ is symmetric and finite
depth, and by Lemma~\ref{lem:transfer}
\begin{equation}
G_{(U_sU_0^\dagger)^\dagger c\,(U_sU_0^\dagger)}\bigl(U_0\psi_0,\,U_0H_0U_0^\dagger\bigr)=G_c\bigl(U_s\psi_0,\,
U_sH_0U_s^\dagger\bigr),
\end{equation}
whose winding is $\sum_\alpha s_\alpha$. Both states are in the trivial phase of $\psi_0$ and both Green's functions
are zero-free. For instance $s=1^8$ gives $\Wn=8$. If $\sum_\alpha s_\alpha\neq0$, the windings differ.
A connecting path scales the angles of $U_0$ to zero and then those of $U_s$ up from zero. It passes through
$\psi_0$, where $G_c\equiv0$.

\paragraph{Numerical confirmation.}
At $\theta=0.05$, $0.2$ and $0.35$, fourteen offset patterns, with $\sum s$ taking the values $-1$, $0$, $1$, $2$,
$3$, $4$, $7$, $8$ and $9$, all give $\Wn=\sum s$ in an exact Majorana-monomial computation, and an independent code agrees on the patterns it
covers; a sixteen-qubit state-vector window reproduces the entries $+a$ and $-b$ of $D(r)$ at $r=0,1$ for $s=e_1$.
The off-diagonal entries vanish exactly, the diagonal entries match $a$ and $b$ to nine digits (at $\theta=0.2$,
$a=3.885166\times10^{-3}$ and $b=2.173469\times10^{-2}$), and the imaginary parts of $D$ and of the even--even and
odd--odd blocks are below $10^{-17}$.

\subsection{Inside the Kitaev phase: the relay (Theorem~\ref{thm:bdi}(c))}\label{app:bdi-relay}

\paragraph{Reference.}
The Kitaev sweet spot $H=\sum_xi\,c'_xc_{x+1}$, with the on-site cell assignment, is a product of bond clusters
$(c'_x,c_{x+1})$. Each flipped bond costs $2$, so $R=1/(2\cdot\#\text{flips})$, and $D(k)=-e^{-ik}/2$, with $\Wn=-1$
and $\smin=1/2$.

\paragraph{Gates.}
With a four-site supercell $n$, the two layers are
\begin{align}
g_1(n)&=c'_{4n+2}\,c_{4n+4}\,c'_{4n+4}\,c'_{4n+5}\vann(\text{angle }\theta_1,\text{ applied first}),\\
g_2(n)&=c'_{4n+1}\,c'_{4n+2}\,c_{4n+4}\,c'_{4n+4}\vann(\text{angle }\theta_2),
\end{align}
each gate being $e^{i\theta_\ell g_\ell(n)}$. Each $g_\ell(n)$ is a product of four distinct Majoranas, hence
Hermitian, with one $\T$-even and three $\T$-odd factors, so $\T g\T^{-1}=-g$; it is parity-even. Supports within
each layer are disjoint, and the circuit is invariant under translation by four sites. The fields $c_{4n+1}$,
$c_{4n+2}$ and $c_{4n+3}$ are in no gate.

\paragraph{The relay.}
Write $M_n=c'_{4n+2}\,c_{4n+4}\,c'_{4n+4}$. Then
\begin{equation}
\valigned{U^\dagger c'_{4n+1}U\vamp=\cos2\theta_1\cos2\theta_2\,c'_{4n+1}\vnl+\sin2\theta_1\sin2\theta_2\,c'_{4n+5}
\vnl+i\bigl(\cos2\theta_1\sin2\theta_2\,M_n-\sin2\theta_1\cos2\theta_2\,M_{n-1}\bigr).}
\end{equation}
The interacting relay thus moves a fraction $\sin2\theta_1\sin2\theta_2$ of the one-quasiparticle weight of the
$\T$-odd field $c'_{4n+1}$ one supercell to the right, with no compensating move of any $\T$-even field.

\paragraph{Closed form.}
Let $\tilde c=-\tfrac12\cos2\theta_1\cos2\theta_2$ and $\tilde s=-\tfrac12\sin2\theta_1\sin2\theta_2$. With rows
indexed by the $\T$-even fields $c_{4n+i}$ and columns by the $\T$-odd fields $c'_{4n+j}$, $i,j=1,\dots,4$, the
matrix $D(K)$ has entries $\tilde c$ at $(2,1)$, $(3,2)$, $(4,3)$ and $\tilde ce^{-iK}$ at $(1,4)$, plus
$\tilde se^{-iK}$ at $(2,1)$, and all other entries vanish. In words: every base bond, pairing $c_{x+1}$ with
$c'_x$, keeps the amplitude $\tilde c$, and the relay adds the pairing of $c_{4n+2}$ with $c'_{4n-3}$, in the
previous supercell, with amplitude $\tilde s$.
The derivation is the bookkeeping of flipped bonds in Sec.~\ref{sec:mechanism} and Table~\ref{tab:relay}: each
dressed field is a sum of at most four monomials, a $\T$-even and a $\T$-odd term pair only if they flip the same
bonds up to translation by a multiple of four, and only the one-bond terms do. The matrix agrees with exact monomial
algebra at $40$ random angle pairs (maximal deviation $0$) and, at the witness angles, with a $17$-qubit
state-vector computation.
Hence
\begin{equation}
\det D(K)=-\tilde c^{\,3}e^{-iK}\bigl(\tilde c+\tilde se^{-iK}\bigr).
\end{equation}
The factor $e^{-iK}$ winds once negatively, and $\tilde c+\tilde se^{-iK}$ winds once negatively exactly when
$|\tilde s|>|\tilde c|$. So
\begin{equation}
\Wn=-1-\bigl[\,|\tilde s|>|\tilde c|\,\bigr]=\begin{cases}-2&\text{if }|\tan2\theta_1\tan2\theta_2|>1,\\
-1&\text{otherwise},\end{cases}
\end{equation}
and $G_c$ is zero-free if and only if $\cos2\theta_1\cos2\theta_2\neq0$ and $|\tan2\theta_1\tan2\theta_2|\neq1$.
At $|\tan2\theta_1\tan2\theta_2|=1$ the computed $\smin$ is $3\times10^{-17}$, as the closed form requires.

\paragraph{The witness.}
At $(\theta_1,\theta_2)=(\pi/3,\pi/8)$, $\tilde c=\sqrt2/8$, $\tilde s=-\sqrt6/8$ and
$|\tan2\theta_1\tan2\theta_2|=\sqrt3>1$, so $\Wn=-2$, with $\smin=\min(|\tilde c|,\,|\tilde s|-|\tilde c|)
=(\sqrt6-\sqrt2)/8=0.129410$. The time-reversal-invariant values are $\det D(0)=-\tilde c^{\,3}(\tilde c+\tilde s)
=+7.149\times10^{-4}$ and $\det D(\pi)=\tilde c^{\,3}(\tilde c-\tilde s)=+2.668\times10^{-3}$, so
$\det D(0)\det D(\pi)>0$. Before dressing, $\det D(K)=-e^{-iK}/16$ and the product is negative. The class-D-type
sign $\operatorname{sgn}\det D(0)\det D(\pi)$, and with it $\Wn\bmod2$, therefore flips inside the Kitaev phase.
Checks: the light-cone evaluation agrees with padded segments to $6\times10^{-17}$ and with a ring of $16$ cells to
$8\times10^{-17}$ (same code); an independent $17$-qubit state-vector computation reproduces $\tilde c=+0.176776695$ and $\tilde s=-0.306186218$, with
zeros elsewhere.

\paragraph{Gate--cluster graph.}
Layer~1 alone joins the bonds $4n+2,\dots,4n+5$ into finite blocks; with $\theta_2=0$, $\tilde s=0$ and $\Wn=-1$.
Layer~2 joins the bonds $4n+1,\dots,4n+4$, which links consecutive layer-1 blocks, so the graph of the full circuit
has an infinite component, as Proposition~\ref{prop:P012}(P1) requires for a change of $\Wn$.

\section{Peierls--Hubbard constructions and exact certificates}\label{app:manmana}

This appendix gives the two witnesses of Theorem~\ref{thm:manmana}: the two-layer bond circuit of part~(a), whose
coefficients are identified in $\mathbb Q(\sqrt3)$, and the one-layer $\Lambda$-gadget of part~(b), first in floating point at
$U_H=12$ and then in exact rational arithmetic at $U_H=1333/111$.

\subsection{Conventions}\label{app:mm-conv}

\paragraph{The invariant.}
With $g=G(0,k)$ written in the sublattice basis where $\Sigma=\operatorname{diag}(1,-1)$, chiral symmetry gives
$g=\bigl(\begin{smallmatrix}0&v\\v^\dagger&0\end{smallmatrix}\bigr)$, and $\Nn$ counts the eigenvalues of the off-diagonal block $v(k)$
that wind around the origin [Eq.~(8) of Ref.~\cite{Manmana2012}]. Here $v=g_{AB}$ per spin. The two computations
below use opposite Fourier orientations for $v$, stated in each case; the sign of $\Nn$ depends on the orientation,
and $|\Nn|$ does not. With SU(2), $g$ is spin-diagonal and spin-independent, so $\Nn$ is
twice the winding of $v$ for one spin. As printed, Eq.~(3) of Ref.~\cite{Manmana2012} does not reproduce its
Eq.~(8): for $v=e^{ik}$, $\operatorname{tr}\Sigma g^{-1}\partial_kg=-2i$, so Eq.~(3) gives $-1$ while Eq.~(8) gives
$+1$. This sign does not affect $|\Nn|$ or $\Nn\bmod4$, which is all we use. We calibrate against the inter-cell
dimer state of their Fig.~2, which they assign $\Nn=2$. Since $\Nn$ counts complex fermions, it is half the Majorana
count \cite{Manmana2012}.

\paragraph{Hopping sign.}
Eq.~(15) of Ref.~\cite{Manmana2012} writes the hopping as $+(t\pm\delta t)(c^\dagger c+\mathrm{h.c.})$, while their
footnote~32 states a convention in which $t\to-t$. The gauge $c_B\to-c_B$ maps one sign to the other and flips the
sign of every generator that is odd in $c_B$, so each witness below exists in either convention with the matching
gate sign; we state the sign used in each case.

\paragraph{Symmetries.}
Time reversal is $\T=K$, complex conjugation in the occupation basis, and Kramers time reversal is
$\Theta=e^{-i\pi S^y}K$. The particle--hole map of Eq.~(17) of Ref.~\cite{Manmana2012} is
$c^\dagger_{j\sigma}\to(-1)^jc_{j\sigma}$, $c_{j\sigma}\to c^\dagger_{j\sigma}(-1)^j$. Their operator $\Sig$ of
Eq.~(18) is a product $\prod_mF_m$ with $F_m=c_m^\dagger+s_mc_m$ and $s_m=(-1)^j$, so $F_m^2=s_m$, $F_mc_mF_m^{-1}
=s_mc_m^\dagger$ and $F_nc_mF_n^{-1}=-c_m$ for $n\neq m$. With $2L$ factors this gives, in any factor ordering,
\begin{equation}
\Sig c_j\Sig=-(-1)^jc_j^\dagger .
\end{equation}
Their Eq.~(19) as printed holds for $\Sig(-1)^F$; the sign is immaterial, since $(-1)^F$ commutes with $H$ and with
every gate. As maps of the fields, $\Sig$ and the particle--hole map $P$ of Eq.~(17) differ by $(-1)^F$, so
$\Sig\propto P(-1)^F$, and both are unitary. The chiral symmetry is $C=\Sig\T$, a particle--hole transformation
combined with time reversal \cite{Manmana2012}, and is antiunitary. Table~\ref{tab:symm} collects these names.

\subsection{The two-layer bond circuit (Theorem~\ref{thm:manmana}(a))}\label{app:mm-ce3}

\paragraph{Reference.}
Cell $j$ holds the sites $A_j=2j$ and $B_j=2j+1$, each with a spin-$\tfrac12$ fermion. The reference Hamiltonian is
$\sum_jh_j$ with
\begin{equation}
\valigned{h_j\vamp=-\sum_\sigma\bigl(c^\dagger_{A_j\sigma}c_{B_j\sigma}+\mathrm{h.c.}\bigr)\vnl+U_H\!\!\sum_{i\in\{A_j,B_j\}}\!\!
(n_{i\uparrow}-\tfrac12)(n_{i\downarrow}-\tfrac12),\vsep U_H\vamp=2,}
\end{equation}
which is Eq.~(15) of Ref.~\cite{Manmana2012} at full dimerization, with the hopping sign $H_{\rm hop}=-\sum(c^\dagger_A
c_B+\mathrm{h.c.})$. Its ground state is the product of dimer singlets, unique, with energy $-\sqrt5$ per cell and
gap $\sqrt5-1$, both for neutral excitations and for adding or removing a particle.

\paragraph{The circuit.}
For a bond $(i,j)$ with $i$ and $j$ on opposite sublattices, let $n_i=\sum_\sigma n_{i\sigma}$ and
\begin{equation}
\vlines{T^-_{ij}=\sum_\sigma\bigl(c^\dagger_{i\sigma}c_{j\sigma}-c^\dagger_{j\sigma}c_{i\sigma}\bigr),\vsep
O_1=(n_i+n_j-2)\,T^-_{ij},\qquad O_2=\{n_i-n_j,\,T^-_{ij}\} .}
\end{equation}
$O_1$ and $O_2$ commute. The gate on the ordered pair $(i,j)$ is $g_{(i,j)}=\exp(\tfrac\pi4O_1+\tfrac\pi{12}O_2)$, and
\begin{equation}
U=\prod_jg_{(B_j,A_{j+1})}\cdot\prod_jg_{(A_j,B_j)},
\end{equation}
so the intra-cell layer acts first. Exactly, with $Y=O_1+O_2/4$ and $P_N$ the projector on bond particle number
$N$,
\begin{equation}
\vlines{g=1+\sum_NP_N\bigl[(c_N-1)(-Y^2)+s_NY\bigr],\vsep (c_N,s_N)=\begin{cases}(1/\sqrt2,\,1/\sqrt2),&N=1,3,\\
(1/2,\,\sqrt3/2),&N=2:\end{cases}}
\end{equation}
a rotation by $\pi/4$ on the sectors $N=1,3$, and by $\pi/3$ on $N=2$, between the covalent singlet and the
symmetric doublon state. This form agrees with direct exponentiation to $10^{-14}$.

\paragraph{Symmetries.}
Checked on every bond of a three-cell chain: the generator is anti-Hermitian and real ($\T=K$), and commutes with the
charge, $S^z$ and $S^+$; Eq.~(17) of Ref.~\cite{Manmana2012}, implemented as an exact unitary, leaves the generator
and $H$ invariant, and so does the chiral symmetry, implemented as $P$ composed with $K$, which is $C$ up to
$(-1)^F$. The circuit commutes with translation
by one cell, U(1), SU(2) ($S^-$ follows from $S^+$ and unitarity), $\T$, Kramers $i\sigma^yK$ (from SU(2) together
with reality), the particle--hole map and the chiral symmetry. Bond inversion is broken: inversion about a bond
centre maps $O_1\to-O_1$ and $O_2\to+O_2$ on the image bond, and the four-site reduced density matrix of the
dressed state has trace distance $0.044$ from its inversion image, while the reference state is symmetric to
$10^{-16}$.

\paragraph{Result.}
The dressed Green's function is spin-diagonal and spin-independent, and $g_{AA}=g_{BB}=0$. Before dressing,
$g_{AB}(k)$ is a nonzero constant and $\Nn=0$. This computation uses $g_r=g(A_r,B_0)$ and
$g_{AB}(k)=\sum_rg_re^{-ikr}$. After dressing, $g_{AB}(k)=g_0+g_1e^{-ik}+g_2e^{-2ik}$, the other offsets vanishing
by support, with
\begin{equation}
\vlines{g_0=-\tfrac{23}{512}(2-\sqrt3),\qquad g_1=-\tfrac{113}{640}-\tfrac{11\sqrt3}{2048},\vsep
g_2=-\tfrac{11}{512}(2-\sqrt3),}
\end{equation}
numerically $g_0=-0.0120367801$, $g_1=-0.1858655073$ and $g_2=-0.0057567209$. These values were obtained as
follows. The gate entries lie in $\mathbb Q(\sqrt2,\sqrt3)$ and the dimer ground state at energy $-\sqrt5$ brings
in $\sqrt5$; the Green's function is a rational function of these with rational coefficients. Evaluating it at all
eight Galois conjugates of the inputs isolates the rational coordinates of each coefficient in the basis
$\{\sqrt S:S\subseteq\{2,3,5\}\}$. These coordinates were recognized as rationals from double-precision values, with
residual at most $3\times10^{-16}$; only the coordinates of $1$ and $\sqrt3$ are nonzero.

\paragraph{Certificate.}
With $w=e^{-ik}$, $|g_1|-|g_0|-|g_2|=0.1680720>0$, so by Rouch\'e's theorem $g_0+g_1w+g_2w^2$ has no zero on
$|w|=1$ and exactly one zero inside, at $w=-0.0649$. The margin exceeds the floating-point error by many orders of
magnitude. The winding is $-1$ per spin in this orientation, the same as that of the inter-cell dimer state of
Fig.~2 of Ref.~\cite{Manmana2012} in the same orientation, to which they assign $\Nn=2$. So $\Nn$ goes from $0$ to $2$ (Majorana winding
$4$), with a zero-free Green's function and minimum singular value $0.168$. A separate code, on an open chain of four
cells ($16$ modes) with the ground state found by Lanczos and the dressed system evaluated through
$H'=UHU^\dagger$ and MINRES, reproduces every coefficient to $7\times10^{-15}$. Along the path that scales the
generator by $s$, the winding changes between $s=0.7$ and $s=0.8$ through a bulk Green's-function zero, at fixed
gap.

\paragraph{The other hopping sign.}
With $H_{\rm hop}=+\sum(c^\dagger_Ac_B+\mathrm{h.c.})$ and the same gate, $g_0=\tfrac{23}{512}(2+\sqrt3)$,
$g_1=\tfrac{113}{640}-\tfrac{11\sqrt3}{2048}$ and $g_2=\tfrac{11}{512}(2+\sqrt3)$. The discriminant $g_1^2-4g_0g_2$ is
negative and $|w|^2=g_0/g_2=23/11$ for both roots, which lie outside the closed unit disk, so $\Nn$ stays $0$. Flipping
the gate sign restores the witness, by the gauge argument of Appendix~\ref{app:mm-conv}.

\paragraph{Edge.}
On an open chain, the gates inside the chain form a symmetric unitary $U_{\rm open}$, and $U_{\rm open}H_{\rm open}
U_{\rm open}^\dagger$ is unitarily equivalent to decoupled dimers: on three cells its ground state is unique with gap
$\sqrt5-1$ at $N=5,6,7$, so there are no zero-energy edge states. The chiral block of the open-chain Green's function
has singular values $(0.196,0.178,1.39\times10^{-4})$; the smallest has its left vector on $A_0$ and its right vector
on $B_2$. These approximate edge zeros are of the type the Essin--Gurarie relation, Eq.~(11) of
Ref.~\cite{Manmana2012}, allows. Applying only the gates of a half-chain likewise gives a Hamiltonian unitarily
equivalent to the dimer chain, with $\Nn=0$ on one side, $\Nn=2$ on the other, and no zero-energy states.

\subsection{The \texorpdfstring{$\Lambda$}{Lambda}-gadget (Theorem~\ref{thm:manmana}(b))}\label{app:mm-lambda}

\paragraph{Model.}
At full dimerization Eq.~(15) of Ref.~\cite{Manmana2012} reduces to Hubbard dimers with hopping $t_d$ ($=2t$),
interaction $U_H$ and half filling; we take $H_0=t_d\sum_{\rm dimers}\sum_\sigma(c^\dagger_{B\sigma}c_{A\sigma}+
\mathrm{h.c.})+U_H\sum_j(n_{j\uparrow}-\tfrac12)(n_{j\downarrow}-\tfrac12)$ with $t_d=1$. In the arrangement of their
Fig.~1 the dimer is the unit cell $(A_x,B_x)$ and $\Nn=0$; the base has $v(r)=\delta_{r,0}\,g_{12}$, with
$g_{12}=-1/13$ at $U_H=12$. In the arrangement of their Fig.~2 the dimer is $(B_x,A_{x+1})$ and $|\Nn|=2$. For
this gadget $v(r)=g(A_0,B_r)$ and $v(k)=\sum_rv(r)e^{-ikr}$.

\paragraph{Ingredient.}
The one-site composite $\Lambda_{B\sigma}=c_{B\sigma}(n_{B,-\sigma}-\tfrac12)$ lives on the $B$ sublattice but
transforms under $\Sig$ like an $A$-sublattice field: in the convention $\Sig c_B\Sig=c_B^\dagger$, $\Sig(n_{-\sigma}
-\tfrac12)\Sig=\tfrac12-n_{-\sigma}$, so $\Sig\Lambda_B\Sig=-\Lambda_B^\dagger$, while $c_A^\dagger\to-c_A$. It equals
$-\tfrac12c_{B\sigma}$ on states with the $-\sigma$ orbital empty and $+\tfrac12c_{B\sigma}$ when that orbital is
occupied, so the particle and hole channels of its $\omega=0$ correlator with $c_B$ do not cancel, unlike those of
$g_{BB}$.

\paragraph{Gates.}
The plain gadget is
\begin{equation}
K_x=i\sum_\sigma\bigl(c^\dagger_{A_x\sigma}\Lambda_{B_{x+1}\sigma}-\mathrm{h.c.}\bigr),\qquad U=\prod_xe^{i\theta
K_x}.
\end{equation}
The gates act on the disjoint supports $(A_x,B_{x+1})$, so the circuit has depth one and is invariant under
translation by one cell. The inversion-symmetric variant adds $i\sum_\sigma(c^\dagger_{B_{x+1}\sigma}\Lambda_{A_x\sigma}
-\mathrm{h.c.})$ to the same generator. Each generator is Hermitian and commutes with U(1) and SU(2) ($S^z$ and
$S^+$); it satisfies $\T K\T^{-1}=-K$ and $\Theta K\Theta^{-1}=-K$, and $\Sig K\Sig=K$. By the transformation rules
above, $c_A^\dagger\Lambda_B+c_A\Lambda_B^\dagger$ is $\Sig$-invariant, which gives the last identity by hand. The
reference $H_0$ and its ground state are invariant under all of these and under bond-centred inversion
$A_x\leftrightarrow B_{-x}$. The plain circuit is not inversion-symmetric, while the variant satisfies $IUI^{-1}=U$.
These identities were checked numerically on a three-dimer ring with every operator built literally: the gate
identities to $10^{-14}$ or better, and the Kramers invariance of $H_0$ to $2\times10^{-13}$. At the rational point
of Appendix~\ref{app:mm-exact} the gate identities other than the Kramers one (Hermiticity, U(1), SU(2), $\T$,
$\Sig$, and the variant's bond-exchange invariance) are verified exactly.

\paragraph{Floating-point results.}
The following are double-precision numerics ($t_d=1$). The witness values of the first, second and fourth items,
and the control, agree between two independent codes; the ranges and the zero history of the last two items come
from one code.
\begin{itemize}
\item Fig.~1 dimers, $U_H=12$, plain gadget at $\theta=2.2$: $v(0)=-0.003256$, $v(1)=-0.036600$ and
$v(2)=-0.016175$, so
$v(k=0)=-0.056032$ and $v(k=\pi)=+0.017168$; $|\Nn|=2$ and $\min_k|v(k)|=0.017168$. The same-sublattice and
spin-flip blocks are below $4\times10^{-16}$, and vanish by $\Sig$.
\item Fig.~2 dimers with the gate on $(A_x,B_x)$: $|\Nn|$ goes from $2$ to $0$, with $\min_k|v(k)|=0.017168$.
\item Control, an intra-dimer gate on Fig.~1 dimers: $\Nn=0$.
\item Inversion-symmetric variant, $U_H=12$, $\theta=1.2$: $|\Nn|=2$, $\min_k|v(k)|=0.009899$.
\item Ranges: $|\Nn|=2$ for the plain gadget at all sampled $\theta\in[1.86,2.8]$ at $U_H=12$, at
$\theta\in\{1.9,2.2,2.65\}$ at $U_H=20$, and for $\theta\in[2.05,2.60]$ (step $0.05$) at $U_H=8$; for the variant at
$\theta\in\{1.2,1.4\}$ at $U_H=12$ (at $\theta=1.4$ with the thin margin $\min_k|v(k)|=0.0016$). At $U_H=8$, $|\Nn|=4$, zero-free, at $\theta\in\{1.90,1.95,2.00,2.65\}$; these points
have $\Nn\equiv0\pmod4$ and are not further witnesses.
\item Along $\theta$ at $U_H=12$, a complex-conjugate pair of zeros enters the unit disk at $k\approx\pi\pm0.1$ between
$\theta=1.84$ and $1.85$ ($|\Nn|$ from $0$ to $4$), and one zero leaves through the time-reversal-invariant momentum
$k=\pi$ between $\theta=1.85$ and $1.86$ ($|\Nn|$ from $4$ to $2$).
\end{itemize}
Since $v(r)$ is real, $v(-k)=v(k)^*$, so a zero-free winding per spin is odd if and only if $v(0)$ and $v(\pi)$ have
opposite signs. This makes $\Nn\equiv2\pmod4$ an open condition in parameter space.

\subsection{Reduction to a ring of three dimers}\label{app:mm-ring}
For the $\Lambda$-gadget on Fig.~1 dimers, $\tilde c_{A_0}=U^\dagger c_{A_0}U$ is supported on dimers $\{0,1\}$ and
$\tilde c_{B_r}$ on $\{r-1,r\}$. In a dimer product state, $g(A_0,B_r)$ vanishes unless the two supports share a
dimer, so only $r\in\{0,1,2\}$ contribute; on a ring of three dimers these are distinct residues, and the wrap gate
$(A_2,B_0)$ commutes with both fields. The same holds for the same-sublattice blocks, with $r\in\{-1,0,1\}$. The
three-dimer ring therefore gives the infinite-chain coefficients $v(r)$ exactly. A four-dimer ring agrees with it to
all printed digits, including $v(-1)=0$, and an independent brute force on four dimers with all gates placed
reproduces $v(r)$ to $7\times10^{-18}$.

\subsection{Exact witnesses at \texorpdfstring{$U_H=1333/111$}{U=1333/111}}\label{app:mm-exact}

At $U_H=1333/111\approx12.009$ and $t_d=1$, on Fig.~1 dimers at half filling, both gadgets take $\Nn$ from $0$ to
$\pm2$ with a zero-free Green's function, in exact rational arithmetic. The argument has six steps.
\begin{enumerate}
\item \emph{Exact gates.} Write $K=iM$ with $M$ real antisymmetric in the occupation basis. On the two-site Fock
space the variant satisfies $K^3=4K$ (spectrum $0,\pm2$), so
\begin{equation}
e^{i\theta K}=1-\tfrac{\sin2\theta}{2}M+\tfrac{1-\cos2\theta}{4}M^2 .
\end{equation}
At $\tan\theta=18/7$, $\sin2\theta=252/373$ and $\cos2\theta=-275/373$. The plain gate satisfies
$K(K^2-\tfrac14)(K^2-1)=0$, so $e^{i\theta K}$ is the degree-four polynomial in $M$ interpolating it on these
eigenvalues; at $e^{i\theta/2}=(105+208i)/233$ its coefficients are rational. Both identities, and the orthogonality
of both gate matrices, are checked exactly.
\item \emph{Exact symmetries.} $[K,N]=[K,S^z]=[K,S^+]=0$ (U(1) and SU(2)). $M$ is real, so $\T e^{i\theta K}\T^{-1}=
e^{i\theta K}$. The map $c_m\to-(-1)^jc_m^\dagger$ of $\Sig$ leaves $K$ invariant, and the variant is invariant under
the exchange of the two sites of its bond, which, with the structure checked in floating point above, gives
bond-centred inversion.
\item \emph{Rational dimer spectrum.} $U_H^2/4+4t_d^2=(1405/222)^2$, so every dimer eigenvalue is rational. The
resolvent $R=(H_0-E_0)^{-1}Q$ is diagonal in a product of exact, orthogonal, unnormalized dimer eigenvectors, and the
ground state is unique.
\item \emph{Finite ring.} By Appendix~\ref{app:mm-ring}, a ring of three dimers is exact for the infinite chain.
\item \emph{Block structure.} The same-sublattice blocks vanish exactly, $v_\downarrow=v_\uparrow$ exactly, and
$g(A_0,B_1)=g(B_1,A_0)$. So $g(k)=\bigl(\begin{smallmatrix}0&v(k)\\v(k)^*&0\end{smallmatrix}\bigr)\otimes1_{\rm spin}$, and $\Nn$ is the
sum over spins of the winding of $v(k)=\sum_rv(r)e^{-ikr}$.
\item \emph{Winding.} The polynomial $p(z)=v_0+v_1z+v_2z^2$ is real. If $p(1)p(-1)<0$, its roots are real, exactly
one lies in $(-1,1)$ and the other outside $[-1,1]$. Then $p$ has no zero on $|z|=1$ and exactly one inside, each
spin winds once, and $|\Nn|=2$. The base is a nonzero constant, $v=(-147852/1924741,0,0)$, with $\Nn=0$.
\end{enumerate}
The exact values are
\begin{widedisplay}%
\begin{align}
\text{variant},\ \tan\theta=\tfrac{18}{7}:\quad & v=\Bigl(-\tfrac{6582518892}{267787290589},\,
-\tfrac{689288479134567166180290204}{20414041634606039003021667125},\,\tfrac{27944028}{38255327227}\Bigr),\\
\text{plain},\ e^{i\theta/2}=\tfrac{105+208i}{233}:\quad & v=\Bigl(-\tfrac{2567357572500}{810397218340723},\,
-\tfrac{2289685995360}{62338247564671},\,-\tfrac{545849081856}{33566748688669}\Bigr).
\end{align}
\end{widedisplay}
Table~\ref{tab:app-exact} gives them rounded, together with $p(\pm1)$. Both witnesses have $p(1)<0<p(-1)$, and the
control at $\tan\theta=1$ has $p(1),p(-1)<0$, so the sign test fails there, as it must. Phase equivalence and the
edge statement are those of Appendices~\ref{app:transfer} and~\ref{app:mm-edge}. The exact computation uses code
written from the model definitions, with a separate checker that shares no code with it and verifies the gate
algebra, the gate symmetries, the block structure, the sign test and the failing control. In floating-point mode the
same code reproduces the independent floating-point values at $U_H=12$ ($\theta=1.2$ for the variant, $\theta=2.2$ for the
plain gadget) to every printed digit, and its floating-point values at $U_H=1333/111$ agree with the exact ones to
about $10^{-16}$. The points $U_H=12$, $\theta\in\{1.2,2.2\}$ themselves remain floating-point results.

\begin{widetable}[t]
\centering
\small
\caption{Exact witnesses on Fig.~1 dimers at $U_H=1333/111$, $t_d=1$, gate on $(A_x,B_{x+1})$: the coefficients
$v(r)$ per spin, rounded from the exact rationals, the values $p(1)=v(k=0)$ and $p(-1)=v(k=\pi)$, and the roots of
$p(z)=v_0+v_1z+v_2z^2$.}
\label{tab:app-exact}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lllllll@{}}
\toprule
Gate & Angle & $v(0),v(1),v(2)$ & $p(1)$ & $p(-1)$ & roots & $|\Nn|$\\
\midrule
variant & $\tan\theta=18/7$ & $-0.024581,\,-0.033765,\,+0.000730$ & $-0.057616$ & $+0.009915$ & $-0.7169,\ 46.94$ & 2\\
plain & $e^{i\theta/2}=\frac{105+208i}{233}$ & $-0.003168,\,-0.036730,\,-0.016262$ & $-0.056160$ & $+0.017300$ & $-0.0898,\ -2.169$ & 2\\
none (base) & --- & $-147852/1924741,\,0,\,0$ & --- & --- & --- & 0\\
variant (control) & $\tan\theta=1$ & $-0.043209,\,+0.003856,\,+0.001600$ & $-0.037753$ & $-0.045465$ & $4.129,\ -6.539$ & 0\\
\bottomrule
\end{tabular}}
\end{widetable}

\subsection{Open chain and edge}\label{app:mm-edge}
Truncate $U$ to the gates inside an open chain of Fig.~1 dimers. The truncated circuit is unitary and symmetric, so
$UH_{\rm open}U^\dagger$ has exactly the spectrum of decoupled dimers: at $U_H=12$, $t_d=1$, a single dimer has the
unique ground state at $-6.3246$ ($N=2$), the triplet at $-6.0$ (gap $0.325$), and charge states at $-1.0$ ($N=1,3$).
The ground state is unique and gapped, with no zero-energy excitation of any kind, poles or collective, at any length
$L$; nothing here is a finite-size effect. Yet the bulk is zero-free with $|\Nn|=2$. The relation between the bulk
windings and the boundary, Eq.~(11) of Ref.~\cite{Manmana2012}, is satisfied by Green's-function zeros at the edge.
The open-chain block $v_{\rm open}$ (rows $A_x$, columns $B_y$) is upper-triangular banded Toeplitz with bulk entries
$v(0),v(1),v(2)$, modified only at the corners ($e_L=-0.034892$, $e_R=-0.007179$). Its smallest singular value is
$4.4\times10^{-4}$ ($L=3$), $3.5\times10^{-7}$ ($L=6$), $2.6\times10^{-11}$ ($L=10$) and $1.7\times10^{-17}$ ($L=16$),
decaying as $|z_1|^L$ with $z_1=-0.0928$ the root of $p$ inside the disk (the other is $-2.17$), while the second
singular value stays near $0.0173\approx\min_k|v(k)|$. The semi-infinite chain therefore has an exact Green's-function
zero at each edge, one per spin, as Toeplitz index theory requires. For the variant at $\theta=1.2$ the decay is
$\sim0.717^L$. Applying $U$ on a half-chain likewise leaves the spectrum of $H_0$ unchanged, so the interface across
which $\Nn$ changes by $2$ carries no zero-energy states.

\section{Proofs of the invariance conditions}\label{app:invariance}

We prove the three parts of Proposition~\ref{prop:P012}, then Theorem~\ref{thm:clifford}, Lemma~\ref{lem:M} and the
remark after it. Each condition excludes one ingredient of the witnesses of Appendices~\ref{app:bdi}
and~\ref{app:manmana}: (P0) excludes interactions, (P1) and (P2) exclude infinite gate--cluster components, and
Theorem~\ref{thm:clifford} excludes non-Clifford angles for single-monomial gates on stabilizer states.

\subsection{Gaussian dressings (P0)}\label{app:inv-p0}
\begin{proof}[Proof of Proposition~\ref{prop:P012}(P0)]
\emph{Step 1.} Let $t_j=\pm1$ be the $\T$-parity of the Majorana $\gamma_j$. Then $\T(i\gamma_j\gamma_k)\T^{-1}=
-t_jt_k\,(i\gamma_j\gamma_k)$, so a quadratic generator with $\T K\T^{-1}=-K$ pairs only Majoranas with $t_j=t_k$.
Hence $U^\dagger aU=O_ea$ and $U^\dagger bU=O_ob$, with $O_e$ and $O_o$ real, orthogonal and local.

\emph{Step 2.} In the spinful setting the same conclusion holds if the symmetries include U(1), $\T$ and $\Sig$, or
the antiunitary chiral symmetry $\Sig\T$ alone: $i(c_A^\dagger c_{A'}-\mathrm{h.c.})$ is symmetric, while
$c_A^\dagger c_B+\mathrm{h.c.}$ is $\Sig$-even but $\T$-even and $i(c_A^\dagger c_B-\mathrm{h.c.})$ is $\T$-odd but
$\Sig$-odd, so under $\Sig\T$ no inter-sublattice generator survives and the symmetric quadratic generators are
same-sublattice hoppings. Under the unitary $\Sig$ alone, $c_A^\dagger c_B+\mathrm{h.c.}$ is allowed, the sublattices
mix, and the step fails; this is why (P0) names $\T$ or $\Sig\T$.

\emph{Step 3.} With $D(k)=\sum_rD_{0,r}e^{ikr}$ as in~\eqref{eq:orientation} and $\hat o(k)=\sum_xo(x)e^{ikx}$, step 1 gives
\begin{equation}
D'(k)=\hat o_e(k)\,D(k)\,\hat o_o(k)^\dagger .
\end{equation}

\emph{Step 4.} Each layer of $U$ is translation-invariant and a product of disjoint blocks, so its symbol is
constant, up to conjugation $S(k)gS(k)^{-1}$ by diagonal phases for blocks that straddle a supercell boundary. Its
determinant is a $k$-independent $\pm1$. The symbol of $U$ is the product of finitely many such layers, because $U$
has finite depth, so $\det D'(k)=\pm\det D(k)$, $\Wn$ is unchanged, and zero-freeness is preserved in both directions.
\end{proof}

\subsection{Finite gate--cluster components (P1)}\label{app:inv-p1}
A \emph{cluster product state} is a pair $(\psi,H)$ with $H=\sum_ch_c$, each $h_c$ acting on a finite cluster $c$ of
Majoranas with unique ground state $\Omega_c$ of definite parity, and $\psi=\bigotimes_c\Omega_c$, the clusters
tiling the chain covariantly under translation. The \emph{gate--cluster graph} of a circuit $U$ has the clusters and
the gates of $U$ as vertices, each gate joined to every cluster its support meets. For a field $f$ supported in a
cluster $c$, let $R^c_f$ be the cell offset of $f$ relative to a fixed reference cell of $c$, and let $n_e(c)$ and
$n_o(c)$ be the numbers of $\T$-even and $\T$-odd fields in $c$.

\begin{proof}[Proof of Proposition~\ref{prop:P012}(P1)]
\emph{Step 1.} Gates in different components touch disjoint sets of clusters, hence have disjoint supports, so
$U=\prod_CU_C$ over the components $C$. Then $U\psi=\bigotimes_CU_C\Omega_C$ and $UHU^\dagger=\sum_CU_Ch_CU_C^\dagger$,
with $h_C=\sum_{c\in C}h_c$, and each $U_C\Omega_C$ is the unique ground state of $U_Ch_CU_C^\dagger$. Translation
invariance and finiteness give finitely many component shapes. So $(U\psi,UHU^\dagger)$ is again a cluster product
state, whose clusters are the components.

\emph{Step 2 (product formula).} For a cluster product state and fields each supported in one cluster, $D_{ij}(r)=0$
unless $a_{0,i}$ and $b_{r,j}$ lie in one cluster, by the parity of the $\Omega_c$. Choose a supercell in which each
flavour has one offset $R_f$ in its cluster type. Then
\begin{equation}
D_{ij}(k)=e^{-ikR_{a_i}}\,d_{ij}\,e^{ikR_{b_j}},
\end{equation}
with $d$ block-diagonal over cluster types. Invertibility forces every block to be square, $n_e=n_o$, and then
\begin{equation}
\Wn=\sum_oR_o-\sum_eR_e .
\end{equation}
For the Kitaev sweet spot with bond clusters, $R_o=0$ and $R_e=1$, which gives $\Wn=-1$.

\emph{Step 3.} Shifting the reference cell of a cluster by $\delta$ changes $\Wn$ by $\delta\,(n_o-n_e)$.

\emph{Step 4.} At the base, zero-freeness makes every cluster balanced, $n_e(c)=n_o(c)$. By Lemma~\ref{lem:transfer}
the dressed winding is that of the fields $F$ in $(U\psi,UHU^\dagger)$, to which step 2 applies with the
components as clusters; here the hypothesis that $G_{U^\dagger FU}$ is zero-free is needed, since a block $d_C$ may
be singular. With $R^C_f=R^c_f+\delta_c$, where $\delta_c$ is the offset of the reference cell of $c$ from that of
its component, the $\delta$ terms cancel cluster by cluster because the clusters are balanced, and
$\Wn(U^\dagger FU)=\Wn(F)$. Enlarging the supercell does not change the winding of the determinant.
\end{proof}

\subsection{Unbalanced clusters: modulo 8 (P2)}\label{app:inv-p2}
Proposition~\ref{prop:P012}(P2) concerns two finite-component dressings $U_0$ and $U_1$ of the same BDI cluster
product state, both with zero-free dressed Green's functions; the base need not be zero-free (for the FK state
$G_c\equiv0$). Write $C_i(c)$ for the component of $U_i$ containing the cluster $c$, and $\operatorname{ref}$ for
reference cells.

\begin{proof}[Proof of Proposition~\ref{prop:P012}(P2)]
By steps 2 and 4 of the proof of (P1), applied to each dressed state,
\begin{equation}
\vlines{\Wn_i=\sum_c\Bigl[\tilde\Wn(c)+\bigl(\operatorname{ref}_c-\operatorname{ref}_{C_i(c)}\bigr)\bigl(n_o(c)-n_e(c)\bigr)
\Bigr],\vsep \tilde\Wn(c)=\sum_{o\in c}R^c_o-\sum_{e\in c}R^c_e ,}
\end{equation}
so that
\begin{equation}
\Wn_1-\Wn_0=\sum_c\bigl(\operatorname{ref}_{C_0(c)}-\operatorname{ref}_{C_1(c)}\bigr)\bigl(n_o(c)-n_e(c)\bigr).
\end{equation}
This is independent of the choice of reference cells, because the components are balanced. Each cluster has a
unique $\T$-symmetric ground state, so $n_e(c)-n_o(c)\equiv0\pmod8$ by the zero-dimensional fact below, and
$\Wn_1-\Wn_0\in8\Z$. For the FK state with $s=0$ and $s=1^8$, only the $B$ clusters contribute, giving
$(0-(-1))\cdot8=8$.
\end{proof}

\paragraph{The zero-dimensional fact.}
\emph{A cluster with a unique $\T$-symmetric ground state has $n_e-n_o\equiv0\pmod8$.} For $2m$ Majoranas of one
type, Ref.~\cite{FidkowskiKitaev2011} (Sec.~VI.A, Eq.~(49)) gives $\hat T\hat P\hat T^{-1}=a\hat P$ with $a=(-1)^m$,
and $\hat T^2=1$ for $m\equiv0,1\pmod4$, $\hat T^2=-1$ for $m\equiv2,3\pmod4$. A unique ground state $\Omega$ has
definite parity and $\hat T\Omega=e^{i\phi}\Omega$, which forces $a=+1$ and $\hat T^2=+1$, so $m\equiv0\pmod4$, i.e.\
$2m\equiv0\pmod8$. For mixed parities, pair each $\T$-odd Majorana with a $\T$-even one into $f=(a+ib)/2$, with
$\T f\T^{-1}=f$. Then $\T=\T_{\rm rest}P_{\rm pairs}^{m'}$, where $m'$ is the number of Majoranas acted on by
$\T_{\rm rest}$, which leaves $\T^2$ and $a$ unchanged; this reduces the cluster to $|n_e-n_o|$ Majoranas of one
type. Ref.~\cite{FidkowskiKitaev2011} does not state the mixed-parity form verbatim. As a check, random
$\T$-symmetric quadratic-plus-quartic Hamiltonians on $29$ pairs $(n_e,n_o)$ with $n_e+n_o\le12$ have a unique
ground state exactly when $n_e-n_o\equiv0\pmod8$, and a twofold degenerate one otherwise.

\begin{remark}
(P2) gives invariance modulo $8$ for finite-component dressings. Infinite components can break it (FK with $s=e_1$:
$\Wn=1$) but need not: for $s=(1,-1,0^6)$ at $\theta=0.2$, $A_0$ is linked to $B_1$, $B_0$ and $B_{-1}$, so the
gate--cluster graph has an infinite component, yet $\Wn=0$; the same holds for $s=(1,-1,1,-1\,|\,1,-1,1,-1)$.
Theorem~\ref{thm:clifford} also preserves $\Wn\bmod8$ without any finiteness hypothesis.
\end{remark}

\subsection{The Clifford obstruction (Theorem~\ref{thm:clifford})}\label{app:inv-p3}

\paragraph{Setting.}
The orientation is~\eqref{eq:orientation}, and $\nu$ is labelled as in Ref.~\cite{FidkowskiKitaev2011}, where
$H_1=-\tfrac i2\sum_jc_{2j}c_{2j+1}$, bonding the $\T$-even $c_{2j}$ to the $\T$-odd $c_{2j+1}$ of the next cell,
has $\nu=1$. In this convention the sweet spot $\sum_xi\,c'_xc_{x+1}$ has $\Wn(c)=\nu=-1\equiv7$; its left half ends
in one $\T$-odd mode, which is the case $k=-1$ of the chains $H_k$ of Ref.~\cite{FidkowskiKitaev2011}. Under the
opposite orientation the sweet spot has $\Wn=+1$, and the congruence of the theorem reads $\Wn\equiv-\nu$. The
Hamiltonian $H=\sum_sS_s$ is a $\T$-symmetric sum of commuting Hermitian Majorana monomials $S_s$, the stabilizers,
with unique ground state $\psi$. The \emph{syndrome} of a monomial is the list of its commutation signs with the
$S_s$. The circuit $U$ is invariant under translation by one supercell, and every gate is $e^{i\theta K}$ with $K$
a single Hermitian, parity-even, $\T$-odd Majorana monomial and $\theta\in(\pi/4)\Z$. A \emph{$\T$-symmetric free dimer state} is the unique joint eigenstate of disjoint bilinears
$i\gamma_e\gamma_o$ that pair every $\T$-even Majorana $\gamma_e$ with a $\T$-odd Majorana $\gamma_o$; if the
$i$-th $\T$-even Majorana of supercell $0$ is paired with a $\T$-odd Majorana of supercell $r_i$, we call $r_i$ its
dimer offset. We work on a ring of $L$ supercells, with $L$ much larger than the range of $U$; the proof and its
checks are written for such rings, and we do not write out the infinite-volume formulation.

\begin{proof}[Proof of Theorem~\ref{thm:clifford}]
\emph{Step 1: dressed fields are monomials, and $D$ pairs only equal syndromes.} For $\theta=m\pi/4$ and a monomial
$M$, $e^{-i\theta K}Me^{i\theta K}$ equals $M$ if $M$ and $K$ commute, and $Me^{2i\theta K}$ if they anticommute,
which is $\pm iMK$ or $\pm M$: again a monomial up to a phase. So every dressed Majorana is $U^\dagger\gamma U=\phi M$
with $|\phi|=1$. For a monomial $M$, $M\psi$ is a joint eigenvector of all $S_s$, and the joint eigenspace of a given
syndrome $\sigma$ is $M_\sigma$ times the ground space, hence one-dimensional by uniqueness. A parity-odd $M$
anticommutes with some stabilizer, since on a ring the total parity lies in the stabilizer group, so $M\psi\perp\psi$
and $R$ is defined on it. Hence, in~\eqref{eq:app-D},
\begin{equation}
D_{fg}=\delta_{\sigma_f\sigma_g}\,\phi_f^*\phi_g/\Delta E_{\sigma_f},\qquad \Delta E_\sigma>0,\quad|\phi|=1 .
\end{equation}

\emph{Step 2: $D$ is a partial permutation.} Dressed elementary fields pairwise anticommute, since
$U^\dagger\gamma U\,U^\dagger\gamma'U=U^\dagger\gamma\gamma'U$. So for two $\T$-even (or two $\T$-odd) dressed fields
$M_i,M_{i'}$, the operator $iM_iM_{i'}$ is Hermitian and $\T$-odd. If they had equal syndrome, $M_iM_{i'}$ would
commute with all stabilizers; a local monomial commuting with all stabilizers maps $\psi$ to the unique state with
the same syndrome, so it acts on $\psi$ as a phase, giving $\langle iM_iM_{i'}\rangle=\pm1$. But $\T$ forces the
expectation of a Hermitian $\T$-odd operator to vanish. (Without $\T$: two fields of one $\T$-parity whose syndromes
lie in one translation orbit give proportional rows or columns of $D(k)$, so zero-freeness excludes them.) Hence $D$
is a partial permutation. For general monomial field sets this step fails: on the sweet spot, $M=c_{x+1}$ and
$M'=MS_{x+4}$ are Hermitian, $\T$-even, of equal syndrome, and commute.

\emph{Step 3: zero-free implies a dimer state.} Zero-freeness forces full rows and columns, hence a bijection $\pi$
such that $iM_xM'_{\pi(x)}$ acts on $\psi$ as $\pm1$. Conjugating by $U$, the disjoint bilinears
$i\gamma_x\gamma'_{\pi(x)}$, which cover every Majorana, act on $U\psi$ as $\pm1$, and their joint eigenstate is
unique. Each pairs a $\T$-even with a $\T$-odd Majorana and is $\T$-even, so $U\psi$ is a $\T$-symmetric free dimer
state. Conversely, if $U\psi$ is a $\T$-symmetric dimer state, every dimer bilinear $i\gamma_e\gamma_o$ lies in its
stabilizer group; then $U^\dagger(i\gamma_e\gamma_o)U=iM_eM_o$ stabilizes $\psi$, so $M_e$ and $M_o$ have equal
syndrome, $D$ is a monomial matrix, and $G_{U^\dagger cU}$ is zero-free. (An even--even bilinear cannot stabilize a
$\T$-symmetric state, because its expectation is $\T$-odd and vanishes.)

\emph{Step 4: the winding and the index.} Each gate is joined to $1$ by $e^{it\theta K}$, $t\in[0,1]$, which commutes
with $\T$ and with fermion parity because $K$ is $\T$-odd and parity-even. So $U_tHU_t^\dagger$ is a symmetric,
gapped, local path, and $\nu(\psi)=\nu(U\psi)$, by the invariance of the $\Z_8$ index along such paths
(Ref.~\cite{FidkowskiKitaev2011}, p.~5), which we take as the standard input; Ref.~\cite{FidkowskiKitaev2011} sketches
it. At a supercell cut, the dimer state $U\psi$ has $n_e$ $\T$-even and $n_o$ $\T$-odd dangling Majoranas, with
$n_e-n_o=\sum_ir_i$. The computation of Sec.~VI of Ref.~\cite{FidkowskiKitaev2011} on that dangling-mode space gives
the row $(n_e-n_o)\bmod8$ of their Table~I. Ref.~\cite{FidkowskiKitaev2011} carries it out for $n_o=0$; the negative
and mixed cases are the same computation, and we have checked all $44$ cases with $1\le n_e+n_o\le8$. The symbol is
$\det D(k)=\operatorname{sgn}(\pi)\prod_ic_ie^{ikr_i}$, whose winding is $\sum_ir_i$. Hence
$\Wn(U^\dagger cU)=\sum_ir_i\equiv\nu(U\psi)=\nu(\psi)\pmod8$.
\end{proof}

\begin{remark}
Zero-freeness carries the first half of the conclusion: under the other hypotheses, $G_{U^\dagger cU}$ is zero-free
if and only if $U\psi$ is a $\T$-symmetric free dimer state. The theorem therefore says nothing about the generic,
non-zero-free case; the relay gates $g_1,g_2$ of Appendix~\ref{app:bdi-relay} at $\theta=\pi/4$ on the sweet spot
are of that kind ($\tilde c=0$). At $\theta_1=\theta_2=\pi/2$ the relay has $\tilde s=0$ and $\Wn=-1$, as the theorem
requires. In computations, $600$ random translation-invariant circuits on a Kitaev ring gave $412$ zero-free cases,
all with $\Wn=-1$, and the equivalence above held on $500$ further random circuits. Circuits whose gate translates
overlap were not covered by these searches.
\end{remark}

\subsection{Single-chain monomials (Lemma~\ref{lem:M})}\label{app:inv-m}
Write $K=\eta\gamma_S$, where $\gamma_S$ is the ordered product of the Majoranas in a finite set $S$, with $k_e$
$\T$-even and $k_o$ $\T$-odd elements, $k=k_e+k_o$ even (parity-even), and $\eta\in\C$. Two monomials $\gamma_S$,
$\gamma_{S'}$ satisfy $\gamma_S\gamma_{S'}=(-1)^{|S||S'|-|S\cap S'|}\gamma_{S'}\gamma_S$.

\begin{proof}[Proof of Lemma~\ref{lem:M}]
\emph{Step 1.} Since $k$ is even, the one-cell translates of $K$ pairwise commute if and only if $|S\cap(S+d)|$ is
even for every $d\neq0$. Each unordered pair of same-type Majoranas in $S$, at cells $x<y$, lies in $S\cap(S+d)$ for
exactly one $d>0$, namely $d=y-x$, so
\begin{equation}
\sum_{d>0}|S\cap(S+d)|=\binom{k_e}{2}+\binom{k_o}{2}=:N .
\end{equation}
If all the intersections are even, $N$ is even. (Summing over $d<0$ as well would give $2N$ and no information.)

\emph{Step 2.} $K=\eta\gamma_S$ is Hermitian if and only if $\eta$ is real ($k\equiv0\pmod4$) or imaginary
($k\equiv2\pmod4$). Since $\T\gamma_S\T^{-1}=(-1)^{k_o}\gamma_S$ and $\T$ is antiunitary,
$\T K\T^{-1}=\eta^*(-1)^{k_o}\gamma_S$, and $\T K\T^{-1}=-K$ forces $k_o$ odd when $k\equiv0\pmod4$ and $k_o$ even
when $k\equiv2\pmod4$. So $(k_e,k_o)$ is (odd, odd) with $k\equiv0\pmod4$, or (even, even) with $k\equiv2\pmod4$.

\emph{Step 3.} $\binom{2a+1}{2}\equiv a$ and $\binom{2a}{2}\equiv a\pmod2$. Write $(k_e,k_o)=(2a+1,2b+1)$ in the first
case and $(2a,2b)$ in the second. In both cases the residue of $k$ forces $a+b$ odd, so $N\equiv a+b\equiv1\pmod2$,
contradicting step 1.
\end{proof}
A brute force over all Hermitian, parity-even, $\T$-odd monomials in windows of $4$, $5$ and $6$ cells ($44$, $184$
and $752$ monomials) finds none with commuting one-cell translates, while $12$, $24$ and $104$ of them have commuting
two-cell translates, and $44$, $80$ and $328$ commuting four-cell translates. So the lemma is sharp for period one.

\paragraph{The remark after Lemma~\ref{lem:M}.}
For $K=c_0c_1c'_0c'_1$, $k_e=k_o=2$ and $k=4$, so $K$ is Hermitian ($\eta=1$ real) and parity-even, and
$\T K\T^{-1}=(-1)^{2}K=K$: it is $\T$-even. Its translate by one cell meets it in $\{c_1,c'_1\}$, an intersection of
size $2$, and translates by two or more cells are disjoint, so all its one-cell translates commute. Consistently with
step 1, $N=\binom22+\binom22=2$ is even. So the $\T$-odd hypothesis of Lemma~\ref{lem:M} cannot be dropped.

\section{Proof of the product-state statement}\label{app:zerofree}

We prove Proposition~\ref{prop:zerofree} in the form in which it was checked: $H$ is any real local Hamiltonian whose
unique gapped ground state is $\Omega=\bigotimes_c\Omega_c$, a product of real ($\T$-invariant) cluster states
$\Omega_c$ of definite parity, the clusters tiling a possibly enlarged unit cell, with the fields of each cluster
assigned to the cell that contains it. The case $H=\sum_cH_c$ with $\Omega_c$ the unique ground state of $H_c$ is
included.

\begin{proof}[Proof of Proposition~\ref{prop:zerofree}]
For each cluster $c$, let $\{v_n\}$ be a real orthonormal basis of the sector of the cluster Fock space whose parity
is opposite to that of $\Omega_c$, and put
\begin{equation}
\vlines{O_n=|v_n\rangle\langle\Omega_c|+|\Omega_c\rangle\langle v_n|,\vsep P_n=i\bigl(|v_n\rangle\langle\Omega_c|-
|\Omega_c\rangle\langle v_n|\bigr).}
\end{equation}
Both are local, fermion-odd and Hermitian; $O_n$ is real, hence $\T$-even, and $P_n$ is imaginary, hence $\T$-odd. In
the notation of~\eqref{eq:app-D}, $a_n=O_n\Omega=v_n\otimes\Omega_{\rm rest}$ and $b_n=-iP_n\Omega=v_n\otimes
\Omega_{\rm rest}$, so $a_n=b_n$, and after Fourier transformation $a_n(k)=b_n(k)$. Hence
\begin{equation}
D(k)=a(k)^\dagger R\,a(k)
\end{equation}
is Hermitian. The vectors $v_n\otimes\Omega_{\rm rest}$ for all clusters and cells are orthonormal (states with
different excited clusters are orthogonal) and orthogonal to $\Omega$ (opposite parity on the excited cluster), and $R$
is positive on the orthogonal complement of $\Omega$. So $D(k)$ is positive definite for every $k$; indeed $\langle
u|R|u\rangle\ge1/\langle u|(H-E_0)|u\rangle$ for unit $u$ gives $D(k)\ge1/E_{\rm var}$, where $E_{\rm var}$ bounds
$\langle u|(H-E_0)|u\rangle$ on these vectors, a bound uniform in the volume for local $H$. By~\eqref{eq:app-D},
$G_F(0,k)=-2i\bigl(\begin{smallmatrix}0&D(k)\\-D(k)^\dagger&0\end{smallmatrix}\bigr)$ is invertible on the whole Brillouin zone, and
$\det D(k)>0$ does not wind, so $\Wn(F)=0$. When $H=\sum_cH_c$, $D(k)=\bigl(\langle v_m|R_c|v_n\rangle\bigr)$ is
independent of $k$, because terms from different clusters are orthogonal, and positive definite because $\Omega_c$ is
unique.
\end{proof}
Nothing in the proof refers to the phase of $H$. For the Kitaev sweet spot with bond clusters the construction gives
$O=c_{x+1}$, $P=-c'_x$ and $D(k)=1/2$; for the Fidkowski--Kitaev cluster it gives $D=\tfrac1{14}1_8$. Random
interacting two-site clusters, and a variant with excitation hopping between clusters that leaves $\Omega$ the ground
state and makes $D(k)$ depend on $k$, also give positive definite $D(k)$ (eigenvalues at least $0.316$ in the latter).
The cell assignment matters: $\Wn(F)=0$ uses the cluster-adapted assignment above, while zero-freeness holds in every
assignment. In the on-site assignment the sweet-spot fields $O=c_{x+1}$ and $P=-c'_x$ sit in cells $x+1$ and $x$, and
$\Wn(F)=-1$, the winding of the elementary field.

\end{document}